\documentclass{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{graphicx}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage{mathrsfs}
\usepackage[margin=1 in]{geometry}
\usepackage{dsfont}
\usepackage{xcolor}
\usepackage{csquotes}
\usepackage[doi=false,isbn=false,url=false,eprint=false,maxbibnames=99,date=year,backend=bibtex]{biblatex}
\renewbibmacro{in:}{}
\AtEveryBibitem{\clearlist{language}}
\usepackage{hyperref}
\usepackage{tikz}
\usepackage{booktabs}
\usepackage{needspace}
\hypersetup{colorlinks=true,linkcolor=black,filecolor=black,urlcolor=black,citecolor=black,
  pdftitle={Hyperbolic branching Brownian motion: drift and speed spectrum}}
\graphicspath{{./figures/}}

\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}

\newtheorem{remark}[thm]{Remark}
\theoremstyle{plain}
\newtheorem{mainthm}[thm]{Theorem}
\newtheorem{maincor}[thm]{Corollary}
\numberwithin{equation}{section}
\numberwithin{thm}{section}

\newcommand*{\eps}{\ensuremath{\varepsilon}}
\newcommand*{\RR}{\ensuremath{\mathbb{R}}}
\newcommand*{\NN}{\ensuremath{\mathbb{N}}}
\newcommand*{\EE}{\ensuremath{\mathbb{E}}}
\newcommand*{\PP}{\ensuremath{\mathbb{P}}}
\newcommand*{\QQ}{\ensuremath{\mathbb{Q}}}
\newcommand*{\DD}{\ensuremath{\mathbb{D}}}
\newcommand*{\HH}{\ensuremath{\mathbb{H}}}
\newcommand*{\II}{\ensuremath{\mathds{1}}}
\newcommand*{\Leb}{\ensuremath{\mathrm{Leb}}}
\newcommand*{\cN}{\ensuremath{\mathcal{N}}}
\newcommand*{\cF}{\ensuremath{\mathcal{F}}}
\newcommand*{\cS}{\ensuremath{\mathcal{S}}}

\newcommand*{\cL}{\ensuremath{\mathcal{L}}}
\newcommand*{\cT}{\ensuremath{\mathcal{T}}}
\newcommand*{\ldim}{\ensuremath{\underline{d}}}
\newcommand*{\udim}{\ensuremath{\overline{d}}}
\newcommand*{\lD}{\ensuremath{\underline{D}}}
\newcommand*{\uD}{\ensuremath{\overline{D}}}
\newcommand*{\dimH}{\ensuremath{\dim_{\mathrm{H}}}}
\newcommand*{\bdr}{\ensuremath{\partial\HH\setminus\{\infty\}}}
\newcommand*{\cI}{\ensuremath{\mathcal{I}}}
\newcommand*{\cA}{\ensuremath{\mathcal{A}}}
\newcommand*{\cE}{\ensuremath{\mathcal{E}}}
\newcommand*{\cM}{\ensuremath{\mathcal{M}}}

\title{Hyperbolic branching Brownian motion: \\ drift and speed spectrum}
\author{David Geldbach\\ \small\texttt{david.geldbach@gmail.com}}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We study branching Brownian motion in the hyperbolic plane in which particles branch at rate $\beta$ and their heights typically decay like $e^{-ct}$. For $c=1/2$ this is hyperbolic branching Brownian motion; otherwise the particles drift along the geodesics through the boundary point $\infty$, towards $\infty$ if $c<1/2$ and away from it if $c>1/2$. For $c=(n-1)/2$ the process is a projection of branching Brownian motion in $\HH^n$. We show that the limit $\mu_\infty$ of the normalised empirical measures has dimension $(\beta/c)\wedge1$ and is absolutely continuous exactly when $\beta>c$. We compare this to the dimension of the limit set $\Lambda$ of accumulation points on the boundary - when $\beta$ is small, $\dim \mu_\infty < \dim \Lambda$. 

Moreover, we compute the dimensions of the subset of particles whose heights decay like $e^{-st}$ for all $s>0$. This results in a family of sets $(\Lambda_s, s>0)$ with $\dim \Lambda_s = f(s) \wedge 1$ whenever $\Lambda_s$ is non-empty, which we call the speed spectrum. Then $\dim\mu_\infty$ is its value at the typical speed and $\dim\Lambda$ its supremum. Finally, there is a new phase that does not exist for the process without drift: for $c>1$ and $c-1/2<\beta<c^2/2$ the process is transient, yet $\Lambda$ has positive Lebesgue measure.
\end{abstract}


\medskip
\noindent\textbf{AI provenance statement.} This preprint was developed with the extensive help of AI systems. The text and the proofs of this first version are written primarily by AI, the conceptualisation of the results and choice of mathematical models is the author's. The results have been partially conjectured in the author's previous work \cite{geldbach_hyperbolic_2025}. The proofs use methods well known to the author, are related to the author's previous work and ideas, but have not yet been fully checked. The AI models used were Claude Fable 5.2, Opus 5.5, and ChatGPT Astra 6.2. A more polished and checked version will be published to arXiv in the future.

\section{Introduction}

A transient branching diffusion leaves two traces on the boundary of its state space: the \emph{limit set} $\Lambda$ of accumulation points of all particles, and the limit $\mu_\infty$ of the normalised empirical measures. The set $\Lambda$ sees every particle, including rare exceptional ones, whereas $\mu_\infty$ sees only the bulk. For branching Brownian motion (BBM) with branching rate $\beta$ in the hyperbolic plane, Lalley and Sellke \cite{lalley_hyperbolic_1997} showed that $\dim\Lambda=\frac12(1-\sqrt{1-8\beta})$ for $\beta\le1/8$ and $\Lambda=\partial\HH$ for $\beta>1/8$, while $\dim\mu_\infty=2\beta\wedge1$ \cite{geldbach_hyperbolic_2025}; so $\dim\mu_\infty<\dim\Lambda$ for all $\beta<1/2$. We refer to Woess \cite{woess_notes_2024} for background on hyperbolic BBM.

This paper further examines this gap and shows what changes when the rate at which particles approach the boundary is varied. The height of a hyperbolic Brownian motion in the upper half-plane decays like $e^{-t/2}$. We modify it so that it decays like $e^{-ct}$ for a parameter $c>0$, which amounts to adding a drift along the geodesics through one boundary point. For $c=(n-1)/2$ the resulting process is a projection of hyperbolic BBM in $\HH^n$ (Section~\ref{sec:model}), so $c$ may be viewed as a continuous dimension parameter $(n-1)/2$. Theorem~\ref{thm:measure} gives the dimension and the Lebesgue type of $\mu_\infty$ and the dimension of $\Lambda$ for all $c>0$. Theorem~\ref{thm:speedspec} sorts the boundary points by the exponential speed at which rays of the genealogical tree reach them and computes the dimension of each level set, simultaneously for all speeds: $\dim\mu_\infty$ is its value at the typical speed and $\dim\Lambda$ its supremum. Theorem~\ref{thm:limitset} and Corollary~\ref{cor:newphase} concern transience and the Lebesgue measure of $\Lambda$. Four thresholds in $\beta$, namely $c-\frac12$, $c^2/2$, $c$ and $c+\frac12$, which equal $0$, $\frac18$, $\frac12$ and $1$ without drift, separate for general $c$ (Table~\ref{tab:glance}), and this produces a phase that does not exist without drift: for $c>1$ there is a range of $\beta$ in which the process is transient but its limit set has positive Lebesgue measure.

\subsection{The model}\label{sec:model}

We work in the upper half-plane $\HH=\{(x,y)\in\RR^2: y>0\}$ with the metric $\sqrt{dx^2+dy^2}/y$. Its boundary $\partial\HH=\{(x,0):x\text{ real}\}\cup\{\infty\}$ is a circle in the Riemann sphere, and $\overline{\HH}=\HH\cup\partial\HH$ is a closed disc. (Lalley and Sellke work in the Poincar\'e disc $\DD$, in which $(0,1)$ corresponds to the origin.)

Fix $c>0$. A \emph{hyperbolic Brownian motion with drift parameter $c$} is the solution of
\begin{equation*}
    dX_t=Y_t\,dH_t,\qquad Y_t=\exp\left(B_t-ct\right),
\end{equation*}
where $(H_t)_t$ and $(B_t)_t$ are independent standard Brownian motions, started at $(X_0,Y_0)=(0,1)$. Its generator is
\begin{equation*}
    \tfrac{1}{2}y^2(\partial_x^2+\partial_y^2)+\big(\tfrac12-c\big)\,y\,\partial_y .
\end{equation*}
Thus $\log Y_t=B_t-ct$: the height decays at exponential rate $c$. For $c=1/2$ this is hyperbolic Brownian motion, the diffusion with generator $\frac12\mathcal L_\HH$ (by It\^o's formula its log-height is a Brownian motion with drift $-\frac12$). For $c\neq\frac12$ there is an additional drift of hyperbolic speed $|c-\frac12|$ along the geodesics through $\infty$: away from $\infty$, that is, faster towards $\bdr$, if $c>\frac12$, and towards $\infty$ if $c<\frac12$. For every $c>0$ the particle still converges almost surely to a point $X_\infty\in\bdr$, since $\int_0^\infty Y_t^2\,dt<\infty$. Its law $\pi_c$ has density proportional to $(1+x^2)^{-c-1/2}$, a rescaled Student $t$-law, which is the Cauchy law for $c=\frac12$ (Lemma~\ref{lem:harm}).

For $c=(n-1)/2$ with an integer $n\ge2$ these are the equations for the height $y$ and the first horizontal coordinate $x_1$ of hyperbolic Brownian motion in the upper half-space $\HH^n=\{(x_1,\dots,x_{n-1},y):y>0\}$: its generator $\frac12y^2\sum_i\partial_{x_i}^2+\frac12y^2\partial_y^2-\frac{n-2}2\,y\,\partial_y$ gives $\log Y_t=B_t-\frac{n-1}2t$ and $dX^i_t=Y_t\,dH^i_t$. Hence, for these $c$, the process studied here is the image of branching Brownian motion in $\HH^n$ under the projection $(x_1,\dots,x_{n-1},y)\mapsto(x_1,y)$ onto a vertical plane, and the drift parameter plays the role of a continuous dimension parameter.

In \emph{hyperbolic BBM with drift}, at time $0$ there is one particle at $(0,1)$; particles move as independent copies of the diffusion above, and each particle independently branches into two at rate $\beta>0$. We denote the particles alive at time $t$ by $\cN(t)$ and their positions by $z_u(t)=(X_u(t),Y_u(t))$, $u\in\cN(t)$. The process is \emph{transient} if every compact subset of $\HH$ is eventually free of particles. The coordinate that drives everything is
\begin{equation*}
    \eta_u(t)=\log Y_u(t)+ct:\qquad (\eta_u(t))_{u\in\cN(t)}\ \text{is a standard BBM on }\RR\text{ with branching rate }\beta,
\end{equation*}
which governs the speeds of the rays defined in Section~\ref{sec:intro:results}.

The \emph{limit set} $\Lambda\subset\partial\HH$ is the set of accumulation points in $\partial\HH$ of $\{z_u(t):u\in\cN(t),\,t\ge0\}$. The normalised empirical measure is
\begin{equation*}
    \mu_t=\frac{1}{|\cN(t)|}\sum_{u\in\cN(t)}\delta_{z_u(t)}.
\end{equation*}
In Section~\ref{sec:constr} we show (Proposition~\ref{prop:constr}) that, almost surely, $\mu_t$ converges weakly on $\overline{\HH}$, as $t\to\infty$, to a random probability measure $\mu_\infty$ on $\partial\HH$ with $\mu_\infty(\{\infty\})=0$ and $\EE\mu_\infty=\pi_c$. It is the normalised image of the natural (Mandelbrot) measure on the rays under the map that sends a ray to its endpoint. For $c=1/2$ the convergence is due to Woess \cite[Theorem 6.7]{woess_notes_2024}, see also \cite{kaimanovich_limit_2023, candellero_boundary_2023}; our proof is self-contained and works for all $c>0$. Figure~\ref{fig:model} sketches the model.

\emph{Conventions.} We write $x$ for the point $(x,0)\in\bdr$ and $B(x,r)=\{x'\in\bdr:|x'-x|<r\}$. Lebesgue measure $\Leb$ and Hausdorff and packing dimensions of subsets of $\partial\HH$ refer to the Euclidean metric on $\bdr$ (so $\Leb(\{\infty\})=0$); since this metric is locally bi-Lipschitz to any smooth metric on the circle $\partial\HH$ and dimensions are countably stable, dimensions do not change if a smooth metric on $\partial\HH$ is used instead. The letter $\RR$ denotes the line on which log-heights, speeds and tilts live.

\subsection{Results}\label{sec:intro:results}

For a finite Borel measure $\nu$ on $\partial\HH$ with $\nu(\{\infty\})=0$ and $x\in\bdr$ let
\begin{equation*}
    \ldim_\nu(x)=\liminf_{r\to0}\frac{\log\nu(B(x,r))}{\log r},\qquad \udim_\nu(x)=\limsup_{r\to0}\frac{\log\nu(B(x,r))}{\log r}
\end{equation*}
(with $\log0=-\infty$). We call $\nu$ \emph{exact dimensional} of dimension $\alpha$, and write $\dim\nu=\alpha$, if $\ldim_\nu=\udim_\nu=\alpha$ $\nu$-almost everywhere, that is, if $\nu(B(x,r))=r^{\alpha+o(1)}$ as $r\to0$ for $\nu$-almost every $x$. Such a $\nu$ is carried by a Borel set of Hausdorff dimension $\alpha$ and gives no mass to sets of smaller dimension (Lemma~\ref{lem:diff}).

\paragraph{The limit measure and the limit set.}

\begin{mainthm}\label{thm:measure}
    Let $c>0$ and $\beta>0$. Almost surely the limit measure $\mu_\infty$ satisfies:
    \begin{enumerate}[label=(\arabic*)]
        \item $\mu_\infty$ is exact dimensional with $\dim\mu_\infty=(\beta/c)\wedge1$;
        \item $\mu_\infty$ is singular with respect to $\Leb$ if $\beta\le c$, and absolutely continuous if $\beta>c$;
        \item if $\beta>c$, its density belongs to $L^2(\Leb)$ if and only if $\beta>c+\frac12$.
    \end{enumerate}
    Almost surely the limit set $\Lambda$ satisfies:
    \begin{enumerate}[label=(\arabic*),resume]
        \item $\dimH\Lambda=\min(1,d)$ if $\beta\le c^2/2$, where $d=c-\sqrt{c^2-2\beta}$; and $\dimH\Lambda=1$ if $\beta>c^2/2$.
    \end{enumerate}
\end{mainthm}

\begin{figure}[p]
    \centering
    \begin{tikzpicture}[x=0.6cm,y=0.6cm,>=stealth,font=\scriptsize]
        \draw[->] (-3.6,0) -- (3.8,0) node[right] {$\bdr$};
        \draw[->,gray] (-1.9,2.3) -- (-1.9,3.1) node[above] {towards $\infty$};
        \draw[dashed,gray] (-3.6,1.4) -- (3.6,1.4) node[right] {$e^{-c}$};
        \draw[dashed,gray] (-3.6,0.65) -- (3.6,0.65) node[right] {$e^{-2c}$};
        \draw[->] (-3.1,2.7) -- (-3.1,1.9);
        \node[left,align=right] at (-3.15,2.3) {drift\\($c>\frac12$)};
        \draw[gray] plot[smooth] coordinates {(-0.25,2.15) (-0.9,1.7) (-1.5,1.15) (-1.8,0.7) (-2.0,0.35) (-2.08,0.1)};
        \draw[gray] plot[smooth] coordinates {(-1.5,1.15) (-1.2,0.75) (-1.05,0.4) (-1.0,0.12)};
        \draw[gray] plot[smooth] coordinates {(-0.9,1.7) (-0.4,1.1) (-0.2,0.6) (-0.3,0.3) (-0.33,0.1)};
        \draw[gray] plot[smooth] coordinates {(0.45,1.45) (1.4,1.2) (1.9,0.8) (2.1,0.45) (2.2,0.15)};
        \draw[gray] plot[smooth] coordinates {(1.9,0.8) (1.65,0.45) (1.6,0.12)};
        \draw[gray] plot[smooth] coordinates {(0.85,0.85) (0.6,0.5) (0.5,0.25) (0.48,0.1)};
        \draw[very thick] plot[smooth] coordinates {(0,3) (0.2,2.6) (-0.25,2.15) (0.1,1.8) (0.45,1.45) (0.85,0.85) (1.0,0.45) (1.07,0.2) (1.1,0.0)};
        \fill (0,3) circle (1.6pt) node[left] {$(0,1)$};
        \fill (1.1,0) circle (1.8pt);
        \node[below] at (1.1,0) {$\Phi(\xi)$};
        \node[right] at (0.3,2.6) {ray $\xi$ of speed $s$};
        \foreach \x in {-2.08,-1.0,-0.33,0.48,1.6,2.2} \draw (\x,-0.07) -- (\x,0.07);
    \end{tikzpicture}
    \caption{Schematic of the model. A typical particle has height $e^{-ct+o(t)}$ (dashed lines: heights $e^{-c}$, $e^{-2c}$); the arrow shows the drift for $c>\frac12$, which points towards $\infty$ for $c<\frac12$. The thick ray $\xi$ has speed $s$ (height $e^{-st+o(t)}$) and endpoint $\Phi(\xi)\in\Lambda_s$; ticks: endpoints of other rays, all of which lie in $\Lambda$.}
    \label{fig:model}

    \vspace{0.8\baselineskip}

    \includegraphics[width=0.52\linewidth]{dimlambda_v3.pdf}
    \caption{Solid: $\dimH\Lambda$ as a function of $\beta$ for $c=\frac12$ (black, thick), $c=1$ (dark grey) and $c=\frac32$ (light grey, thin) (Theorem~\ref{thm:measure}(4)). Dashed, in the same grey levels: $\dim\mu_\infty=(\beta/c)\wedge1$ (Theorem~\ref{thm:measure}(1)). Open squares: $\beta=c$. For $c=\frac12$, $\dimH\Lambda$ jumps at the transience threshold $\beta=c^2/2=\frac18$ from the value $c$ (filled circle) to $1$ (open circle). For $c=1$ it reaches $1$ continuously at $\beta=\frac12=c^2/2=c-\frac12$ (this point coincides with the open square of $c=\frac12$). For $c=\frac32$ it reaches $1$ at $\beta=c-\frac12=1$, strictly inside the transient regime $\beta\le c^2/2=\frac98$ (tick).}
    \label{fig:dimlambda}

    \vspace{0.8\baselineskip}

    \includegraphics[width=0.76\linewidth]{spectrum_v3.pdf}
    \caption{The function $f$ of Theorem~\ref{thm:speedspec}; $\dimH\Lambda_s=f(s)\wedge1$. Left: $c=\frac12$ and $\beta\in\{0.06,0.125,0.3\}$; right: $c=\frac32$ and $\beta\in\{0.6,1,1.1\}$ (solid, dashed, dotted). Ticks on the $s$-axis: the boundary speeds $c\pm\sqrt{2\beta}$ (where positive), at which $f=0$, $\Lambda_s\neq\emptyset$ and $\dimH\Lambda_s=0$. Vertical line: the typical speed $s=c$; open squares: $f(c)=\beta/c$, which equals $\dim\mu_\infty$ here since $\beta<c$. Filled dots: the maximum $f(s^*)=d$ at $s^*=\sqrt{c^2-2\beta}$, drawn for $\beta<c^2/2$; then $\dimH\Lambda=\min(1,d)$. For $\beta=c^2/2$ (left, dashed) the supremum $c$ is approached as $s\downarrow0$ and not attained, and for $\beta>c^2/2$ (left, dotted) $f$ is unbounded near $0$. Grey band: $f>1$. In the right panel $\beta=1$ is the tangency $d=1$.}
    \label{fig:spectrum}
\end{figure}

We keep the notation $d=c-\sqrt{c^2-2\beta}$ for $\beta\le c^2/2$ throughout. For $c=\frac12$, parts (1) and (2) contain the main theorem of \cite{geldbach_hyperbolic_2025}, and part (4) is the formula of Lalley and Sellke \cite{lalley_hyperbolic_1997} (see also \cite[Theorem 7.5]{woess_notes_2024}). Theorem~\ref{thm:measure} extends both to drift and settles the critical case $\beta=c$ (for $c=\frac12$: $\beta=\frac12$), in which $\mu_\infty$ is singular. For $\beta>c+\frac12$, Proposition~\ref{prop:L2} gives an explicit formula for the expected squared $L^2$ norm of the density of the unnormalised limit measure; for $c=\frac12$ it equals $\beta/(\pi(\beta-1))$.

Since $\mu_\infty$ is carried by $\Lambda$, we always have $\dim\mu_\infty\le\dimH\Lambda$. By Theorem~\ref{thm:measure} the inequality is strict exactly when $\beta<c$: for $\beta\le c^2/2$, indeed, $d=2\beta/(c+\sqrt{c^2-2\beta})>\beta/c$, while for $\beta>c^2/2$ we have $\dimH\Lambda=1$, and for $\beta\ge c$ both dimensions equal $1$ (Figure~\ref{fig:dimlambda}). Theorem~\ref{thm:speedspec} locates the missing dimension.

\paragraph{The speed spectrum.} A \emph{ray} $\xi$ is an infinite line of descent in the genealogical tree; $\xi_t\in\cN(t)$ is its member at time $t$ and $z_\xi(t)=z_{\xi_t}(t)$. The ray has \emph{velocity} $\theta$ if $\eta_{\xi_t}(t)/t\to\theta$, and \emph{speed} $s>0$ if $-\log Y_\xi(t)/t\to s$; thus speed $s$ is velocity $c-s$. Its position then converges to a point $\Phi(\xi)\in\bdr$, the \emph{endpoint} of $\xi$ (Lemma~\ref{lem:reg}). Since $-\log Y$ is a Busemann function and the horizontal coordinate converges, $s$ is the linear rate of escape in the hyperbolic metric. A single particle has speed $c$, and so do most rays ($m_0$-almost every ray, Section~\ref{sec:measures}); $c$ is the \emph{typical speed}. For $s>0$ let
\begin{equation*}
    \Lambda_s=\{\Phi(\xi):\ \xi \text{ a ray of speed } s\}\subset\partial\HH,\qquad f(s)=\frac{\beta-(s-c)^2/2}{s}.
\end{equation*}
Since the velocities of rays of the standard BBM $\eta$ lie in $[-\sqrt{2\beta},\sqrt{2\beta}]$, only speeds with $|s-c|\le\sqrt{2\beta}$ can occur; $f$ is positive for $s>0$ with $|s-c|<\sqrt{2\beta}$ and vanishes at those of the boundary speeds $c\pm\sqrt{2\beta}$ that are positive.

\needspace{10\baselineskip}
\begin{mainthm}\label{thm:speedspec}
    Let $c>0$ and $\beta>0$. Almost surely, simultaneously for all $s>0$:
    \begin{enumerate}[label=(\arabic*)]
        \item if $|s-c|>\sqrt{2\beta}$, then $\Lambda_s=\emptyset$;
        \item if $|s-c|=\sqrt{2\beta}$, then $\Lambda_s\neq\emptyset$ and $\dimH\Lambda_s=0$;
        \item if $|s-c|<\sqrt{2\beta}$, then $\Lambda_s\neq\emptyset$ and $\dimH\Lambda_s=f(s)\wedge1$.
    \end{enumerate}
\end{mainthm}

For $|s-c|<\sqrt{2\beta}$ more is true. The set $\Lambda_s$ carries a random probability measure $\mu^s$, the normalised image under $\Phi$ of the branching measure on the rays associated with velocity $c-s$ of $\eta$ (Section~\ref{sec:measures}), and $\mu^c=\mu_\infty$. Almost surely, simultaneously for all such $s$, $\mu^s$ is exact dimensional with $\dim\mu^s=f(s)\wedge1$, it is singular if $f(s)\le1$, and the packing dimension of $\Lambda_s$ equals its Hausdorff dimension (Proposition~\ref{prop:mus}). If $f(s)>1$, then $\mu^s$ is absolutely continuous; this is proved for each fixed $s$ (Proposition~\ref{prop:fixed}), not simultaneously in $s$.

Theorem~\ref{thm:speedspec} explains the gap between the two dimensions of Theorem~\ref{thm:measure} (Figure~\ref{fig:spectrum}). At the typical speed, $f(c)=\beta/c$, so $\dimH\Lambda_c=(\beta/c)\wedge1=\dim\mu_\infty$; indeed $\mu^c=\mu_\infty$. For $\beta<c^2/2$, $f$ is maximal at $s^*=\sqrt{c^2-2\beta}$, with $f(s^*)=d$. For $\beta=c^2/2$ we have $f(s)=c-s/2$, whose supremum $c$ is approached as $s\downarrow0$, and for $\beta>c^2/2$, $f(s)\to\infty$ as $s\downarrow0$. In all cases, by Theorem~\ref{thm:measure}(4),
\begin{equation*}
    \sup_{s>0}\dimH\Lambda_s=\dimH\Lambda .
\end{equation*}
For $\beta<c$ the extra dimension comes from speeds $s<c$.

\paragraph{Transience and the Lebesgue measure of the limit set.}

\begin{mainthm}\label{thm:limitset}
    Let $c>0$ and $\beta>0$. Almost surely:
    \begin{enumerate}[label=(\arabic*)]
        \item if $\beta\le c^2/2$, the process is transient and $\Lambda$ is a compact subset of $\bdr$;
        \item if $\beta>c^2/2$, then $\Lambda=\partial\HH$;
        \item if $\beta<c^2/2$, then $\Leb(\Lambda)>0$ if $c>1$ and $\beta>c-\frac12$, and $\Leb(\Lambda)=0$ otherwise.
    \end{enumerate}
\end{mainthm}

Part (2) extends the result $\Lambda=\partial\HH$ of Lalley and Sellke \cite{lalley_hyperbolic_1997} for $\beta>1/8$ without drift. Parts (1) and (3) give the new phase.

\begin{maincor}\label{cor:newphase}
    Let $c>1$ and $c-\frac12<\beta<c^2/2$. Almost surely the process is transient and $\Lambda$ is a compact subset of $\bdr$ of positive Lebesgue measure.
\end{maincor}

\paragraph{Where the new phase comes from.} Theorem~\ref{thm:limitset}(3) is read off the speed spectrum, except at the tangency; assume $\beta<c^2/2$. If $d<1$, that is, if $c\le1$, or $c>1$ and $\beta<c-\frac12$, then $\dimH\Lambda<1$ and so $\Leb(\Lambda)=0$. If $c>1$ and $\beta>c-\frac12$, then $f(s)>1$ for speeds $s$ near $s^*$, and for each such $s$ the measure $\mu^s$ is absolutely continuous and carried by $\Lambda_s\subset\Lambda$ (Proposition~\ref{prop:fixed}(i), (iii)). Hence $\Leb(\Lambda)>0$, even when $\mu_\infty=\mu^c$ is singular: for $1<c<2$ the whole range of Corollary~\ref{cor:newphase} lies below $\beta=c$, so there $\Lambda$ has positive Lebesgue measure while $\mu_\infty$ is singular of dimension $\beta/c<1$ (Theorem~\ref{thm:measure}); for example, for $c=\frac32$ and $\beta=1.1$, $\dim\mu_\infty=\frac{11}{15}$. At the tangency $\beta=c-\frac12$, $c>1$, we have $\dimH\Lambda=1$ but still $\Leb(\Lambda)=0$, by a self-similarity identity for $\EE\Leb(\Lambda)$ (Proposition~\ref{prop:tangency}). Without drift, by contrast, $\dimH\Lambda$ jumps from $\frac12$ to $1$ at the transience threshold $\beta=1/8$ (Figure~\ref{fig:dimlambda}).

\begin{table}[htb]
    \centering\small
    \begin{tabular}{@{}ll@{\qquad}ll@{}}
        \toprule
        \multicolumn{2}{@{}l}{\emph{Limit measure} $\mu_\infty$ (all $c>0$)} & \multicolumn{2}{l@{}}{\emph{Limit set} $\Lambda$, with $d=c-\sqrt{c^2-2\beta}$}\\
        \midrule
        $\beta\le c$ & singular, $\dim=\beta/c$ & $\beta<c^2/2$, $d<1$ & compact, $\dim=d$, $\Leb=0$\\
        $c<\beta\le c+\frac12$ & a.c., density $\notin L^2$ & $c>1$, $\beta=c-\frac12$ & compact, $\dim=1$, $\Leb=0$\\
        $\beta>c+\frac12$ & a.c., density $\in L^2$ & $c>1$, $c-\frac12<\beta<c^2/2$ & compact, $\dim=1$, $\Leb>0$\\
        & & $\beta=c^2/2$ & compact, $\dim=\min(1,c)$\\
        & & $\beta>c^2/2$ & $\Lambda=\partial\HH$\\
        \bottomrule
    \end{tabular}
    \caption{Summary of Theorems~\ref{thm:measure} and~\ref{thm:limitset}. ``Compact'' means a compact subset of $\bdr$; in these rows the process is transient. Given $\beta<c^2/2$, the condition $d<1$ means $c\le1$, or $c>1$ and $\beta<c-\frac12$. Without drift ($c=\frac12$) the thresholds $c-\frac12$, $c^2/2$, $c$ and $c+\frac12$ are $0$, $\frac18$, $\frac12$ and $1$.}
    \label{tab:glance}
\end{table}

\begin{figure}[!htb]
    \centering
    \includegraphics[width=0.5\linewidth]{phase_v3.pdf}
    \caption{Phase diagram in the $(c,\beta)$-plane; $c=\frac12$ (thin vertical line) is ordinary hyperbolic BBM. On and below the dashed curve $\beta=c^2/2$ the process is transient and $\Lambda$ is a compact subset of $\bdr$; above it, $\Lambda=\partial\HH$. Solid: $\beta=c$; dotted: $\beta=c+\frac12$; dash-dotted: $\beta=c-\frac12$; grey: the range of Corollary~\ref{cor:newphase} (boundaries excluded). See Table~\ref{tab:glance}.}
    \label{fig:phase}
\end{figure}

\subsection{Related work}

Lalley and Sellke \cite{lalley_hyperbolic_1997} computed $\dimH\Lambda$ for hyperbolic BBM and showed $\Lambda=\partial\HH$ for $\beta>1/8$; Theorem~\ref{thm:measure}(4) and Theorem~\ref{thm:limitset}(2) extend this to drift. The limit $\mu_\infty$ exists by Woess \cite{woess_notes_2024} for hyperbolic BBM, and by Kaimanovich and Woess \cite{kaimanovich_limit_2023} and Candellero and Hutchcroft \cite{candellero_boundary_2023} for branching Markov chains; its dimension without drift was computed in \cite{geldbach_hyperbolic_2025}. Lai, Ma and Wang \cite{lai_multifractal_2024} computed the speed spectrum, the Hausdorff dimension of the set of boundary points reached by rays of a given escape speed, for branching random walks with symmetric nearest-neighbour steps on free groups; Theorem~\ref{thm:speedspec} is its analogue for hyperbolic BBM with drift. We use the spine method of Chauvin and Rouault \cite{chauvin_kpp_1988} and Lyons, Pemantle and Peres \cite{lyons_conceptual_1995}, in the form of \cite{hardy_spine_2006}. The treatment of all speeds at once in Section~\ref{sec:simult} follows Attia and Barral \cite{attia_hausdorff_2014}, who use Mandelbrot measures for all parameters at once for branching random walks in $\RR^d$, together with Biggins' uniform convergence of additive martingales on complex domains \cite{biggins_uniform_1992}, of which we include the argument we need.

\subsection{Strategy of the proofs}\label{sec:strategy}

Everything is driven by the vertical coordinate: $\eta_u(t)=\log Y_u(t)+ct$ is a standard BBM on $\RR$. For $|\theta|<\sqrt{2\beta}$ its additive martingale defines a branching measure $m_\theta$ on the rays of the genealogical tree. Its typical rays have $\eta$-velocity $\theta$; for $\theta<c$ they have speed $s=c-\theta$, and the image $M^\theta$ of $m_\theta$ under the endpoint map is a natural measure on $\Lambda_s$. The limit measure is the case $\theta=0$: $\mu_\infty=M^0/W$.

\emph{One speed at a time} (Sections~\ref{sec:spine} and~\ref{sec:limitmeasure}). Under the size-biased (Peyri\`ere) measure the ray is a spine: its $\eta$-coordinate is a Brownian motion with drift $\theta$, it branches at rate $2\beta$, and it carries independent copies of the process. The mass that $M^\theta$ gives to the ball of radius $r$ about the spine's endpoint is a sum over these copies. A copy born at time $\tau$ has weight $e^{-\kappa\tau+o(\tau)}$, $\kappa=\beta-\theta^2/2$, and starts at height $e^{-s\tau+o(\tau)}$. In the conditional mean, copies born before $\frac1s\log\frac1r$ contribute at most about $r\,e^{(s-\kappa)\tau}$ each, and later ones at most about $e^{-\kappa\tau}$. This first-moment computation, conditional on the spine, gives local dimension $\kappa/s=f(s)$ if $f(s)\le1$ and a finite density if $f(s)>1$; no second moments are needed, which makes the critical case accessible. If $f(s)=1$ the ratio of weight to height along the spine is the exponential of a driftless random walk, and a zero--one law along the spine shows that a density would be infinite. The $L^2$ criterion uses the many-to-two formula.

\emph{All speeds at once} (Sections~\ref{sec:speed} and~\ref{sec:simult}). Covering $\Lambda_s$ by the particles at time $n$ whose $\eta$-velocity is close to $c-s$ gives $\dimH\Lambda_s\le f(s)$ for all $s$ simultaneously. For the lower bound, $\theta\mapsto m_\theta$ is made continuous using that $\theta\mapsto W_\theta(n)$ is entire, and the rays at which $M^\theta$ is too concentrated are counted at a single time $N\approx n/s$ by a pair count in a tube. The boundary speeds use Roberts' result \cite{roberts_fine_2015} on the consistent maximal displacement of BBM.

\emph{The limit set} (Section~\ref{sec:limitset}). The lower bounds $\dimH\Lambda\ge\sup_s f(s)\wedge 1$ and $\Leb(\Lambda)>0$ come from the measures $\mu^s$ at fixed speeds. For $\beta<c^2/2$, $\Lambda$ is covered by the descendants of the particles at their first passage below height $r$, and the expected cost is controlled by the first-passage moment $\EE e^{\beta\sigma_L}=r^{-d}$. At $\beta=c^2/2$ this moment computation no longer controls the horizontal displacements. Instead, the critical additive martingale tends to $0$, which keeps all particles below a random height; under the critical Girsanov transform the log-heights become a Brownian motion killed at that height, and its occupation estimates control horizontal displacements. The tangency case uses a self-similarity identity for $\EE\Leb(\Lambda)$. For $\beta>c^2/2$, local survival in a box and a zero--one argument give $\Lambda=\partial\HH$. Section~\ref{sec:limitset} uses only fixed-speed results; Section~\ref{sec:simult} is used nowhere else and can be skipped by a reader interested in $\Lambda$.

\section{Preliminaries}\label{sec:prelim}

We construct the process from two BBMs on $\RR$ with a common genealogy, whose motions are independent given the genealogy: $\eta$ for the log-heights (up to the linear term $ct$) and $H$ for the horizontal noise. We then record the exit law of a single particle, the many-to-one and many-to-two formulas, classical facts on additive martingales and on path regularity, and the facts on local dimensions that we need. Readers familiar with BBM may skip to Section~\ref{sec:spine} and return as needed.

\subsection{Construction and notation}

We use Ulam--Harris labels. Each particle $u$ lives during $[b_u,\zeta_u)$, where $\zeta_u-b_u\sim\mathrm{Exp}(\beta)$, and at time $\zeta_u$ it is replaced by two children $u1,u2$. Along every ancestral path we run two independent standard Brownian motions $\eta$ and $H$, concatenated along ancestry, so that $(\eta_u(t))_{u\in\cN(t)}$ and $(H_u(t))_{u\in\cN(t)}$ are standard BBMs on $\RR$ with the same genealogy whose Brownian increments are independent conditionally on the genealogy, and set
\begin{equation*}
    Y_u(t)=\exp\big(\eta_u(t)-ct\big),\qquad X_u(t)=\int_0^tY_u(r)\,dH_u(r),\qquad z_u(t)=(X_u(t),Y_u(t)).
\end{equation*}
Here $\eta_u(r)$, $Y_u(r)$, etc.\ for $r\le t$ refer to the ancestor of $u$ alive at time $r$, and the \emph{ancestral path} of $u\in\cN(t)$ is the path of $u$ and its ancestors on $[0,t]$. We write $\ell_u(t)=\log Y_u(t)=\eta_u(t)-ct$ for the \emph{log-height}; for a single particle, $\ell_t=\log Y_t=B_t-ct$. Let $(\cF_t)_{t\ge0}$ be the natural filtration. For $u\in\cN(t)$ let
\begin{equation*}
    S_u(x)=X_u(t)+Y_u(t)\,x,\qquad x\in\bdr,
\end{equation*}
which extends to the hyperbolic isometry $z\mapsto X_u(t)+Y_u(t)z$ of $\HH$ mapping $(0,1)$ to $z_u(t)$. The descendants $v$ of $u$, recorded in the coordinates
\begin{equation*}
    \big(\eta_v(t+r)-\eta_u(t),\ Y_v(t+r)/Y_u(t),\ (X_v(t+r)-X_u(t))/Y_u(t)\big)_{r\ge0},
\end{equation*}
form a process $\cT^{(u)}$ with the same law $\PP$ as the whole process, and conditionally on $\cF_t$ the processes $\cT^{(u)}$, $u\in\cN(t)$, are independent (\emph{branching property}). This is exact: $Y_v(t+r)/Y_u(t)=\exp(\eta_v(t+r)-\eta_u(t)-cr)$ and $X_v(t+r)-X_u(t)=Y_u(t)\int_0^r(Y_v(t+r')/Y_u(t))\,dH_v(t+r')$. Quantities computed from $\cT^{(u)}$ carry the superscript $(u)$.

Let $W_t=e^{-\beta t}|\cN(t)|$. Then $W_t\to W$ almost surely and in every $L^p$, $p<\infty$, with $W\sim\mathrm{Exp}(1)$, and $W>0$ almost surely; this is the classical Yule process. For $u\in\cN(t)$, $W^{(u)}$ denotes the limit $W$ computed from $\cT^{(u)}$.

The set of rays is denoted by $\partial\cT$; a ray is identified with the sequence of its members $(\xi_t)_{t\ge0}$, and for $u\in\cN(t)$ the cylinder $[u]$ is the set of rays through $u$. With the topology generated by cylinders $\partial\cT$ is compact, since every $\cN(t)$ is finite.
Velocity and speed of rays are defined in Section~\ref{sec:intro:results}; a ray of velocity $\theta<c$ is a ray of speed $s=c-\theta$.

\subsection{A single particle}

For $s>0$ let $\pi_s$ be the law of $\int_0^\infty e^{B_t-st}\,dH_t$, and for $z=(x,y)\in\HH$ let $\pi^{(s)}_z$ be the law of $x+y\,\zeta$ with $\zeta\sim\pi_s$. By the scaling above, $\pi^{(c)}_z$ is the law of the limit point of a particle started at $z$.

\begin{lem}[Exit law]\label{lem:harm}
    Let $s>0$. The measure $\pi_s$ has the density
    \begin{equation}\label{eq:student}
        q_s(x)=a_s\,(1+x^2)^{-s-\frac12},\qquad a_s=\frac{\Gamma(s+\frac12)}{\sqrt\pi\,\Gamma(s)},\qquad x\in\bdr;
    \end{equation}
    that is, $\pi_s$ is the law of $t_{2s}/\sqrt{2s}$ for a Student $t$-variable $t_{2s}$ with $2s$ degrees of freedom, and $\pi_{1/2}$ is the Cauchy law. Consequently, for $z=(x',y)\in\HH$, $x\in\bdr$ and $r>0$,
    \begin{equation}\label{eq:cauchybound}
        \pi^{(s)}_z(B(x,r))\le\min\Big(1,\frac{2a_sr}{y}\Big),
    \end{equation}
    $\int|\zeta|^p\,\pi_s(d\zeta)<\infty$ for $0<p<2s$, and $\|q_s\|_2^2=a_s^2\sqrt\pi\,\Gamma(2s+\frac12)/\Gamma(2s+1)$.
\end{lem}

\begin{proof}
    Let $z_t=(X_t,Y_t)$ with $dX_t=Y_t\,dH_t$, $Y_t=e^{B_t-st}$, started at $(0,1)$; its generator is $L_s=\frac12y^2(\partial_x^2+\partial_y^2)+(\frac12-s)y\partial_y$. Put $K(x,y)=y^{-1}q_s(x/y)=a_sy^{2s}(x^2+y^2)^{-s-\frac12}$. A direct computation gives $L_sK=0$ on $\HH$. Let $g$ be bounded and continuous on $\bdr$ and
    \begin{equation*}
        u(x,y)=\int_{\bdr} g(a)\,K(x-a,y)\,da=\int_{-\infty}^{\infty} g(x+yv)\,q_s(v)\,dv .
    \end{equation*}
    Differentiation under the integral is justified by the decay of $K$ and its derivatives, locally uniformly in $\HH$, so $u\in C^2(\HH)$, $L_su=0$ and $|u|\le\|g\|_\infty$. By the second expression and dominated convergence, $u(x,y)\to g(x_0)$ as $(x,y)\to(x_0,0)$. By It\^o's formula $u(z_t)$ is a bounded local martingale, hence a martingale. Since $\int_0^\infty Y_t^2\,dt<\infty$, $X_t\to X_\infty=\int_0^\infty Y\,dH$ and $Y_t\to0$ almost surely, so $u(z_t)\to g(X_\infty)$, and bounded convergence gives $\EE g(X_\infty)=u(0,1)=\int g\,q_s$. Thus $\pi_s$ has density $q_s$. The bound \eqref{eq:cauchybound} follows from $q_s\le a_s$ and scaling. The moment claim holds because $q_s(x)\asymp|x|^{-1-2s}$ as $|x|\to\infty$, and the $L^2$ norm is the Beta integral $\int(1+x^2)^{-2s-1}dx=\sqrt\pi\,\Gamma(2s+\frac12)/\Gamma(2s+1)$.
\end{proof}

\subsection{Many-to-one and many-to-two}\label{sec:m2}

Since branching is independent of motion, the many-to-one formula
\begin{equation}\label{eq:many-to-one}
    \EE\left[\sum_{u\in\cN(t)}F\big((z_u(r))_{0\le r\le t}\big)\right]=e^{\beta t}\,\EE\left[F\big((z(r))_{0\le r\le t}\big)\right]
\end{equation}
holds for measurable $F\ge0$, where $z$ is a single particle. For pairs of particles we use the following form, for functionals of ordered pairs of paths that need not be symmetric.

\begin{lem}[Many-to-two]\label{lem:m2}
    For $t\ge0$ and measurable $F\ge0$,
    \begin{equation}\label{eq:m2}
        \EE\sum_{u\neq v\in\cN(t)}F\big((z_u(r))_{r\le t},(z_v(r))_{r\le t}\big)=\int_0^t2\beta\,e^{\beta\tau}e^{2\beta(t-\tau)}\,\EE\big[F(z^1,z^2)\big]\,d\tau,
    \end{equation}
    where, for fixed $\tau$, $z^1$ and $z^2$ are single-particle paths on $[0,t]$ that coincide on $[0,\tau]$ and are driven by independent Brownian motions after $\tau$. In particular $\EE|\cN(t)|(|\cN(t)|-1)=2(e^{2\beta t}-e^{\beta t})$.
\end{lem}

\begin{proof}
    Assign each ordered pair $u\neq v\in\cN(t)$ to the branching event of its most recent common ancestor $w$, at time $\tau$. Let first $F$ be a product $F_0(\zeta|_{[0,\tau]})F_1(\zeta^1|_{[\tau,t]})F_2(\zeta^2|_{[\tau,t]})$, where $\zeta$ is the common part of the two paths. Branching events occur at rate $\beta|\cN(\tau)|\,d\tau$ and the integrand, a function of the path of $w$ up to $\tau$, is predictable, so \eqref{eq:many-to-one} on $[0,\tau]$ produces the factor $\beta e^{\beta\tau}$. At the branching time the two child subtrees are independent copies started from $z_w(\tau)$ (branching property), and \eqref{eq:many-to-one} in each of them produces $e^{\beta(t-\tau)}$ with independent continuations; the two ways of assigning the children to $(u,v)$ contribute equally, by exchangeability of the children, also for asymmetric $F$, which gives the factor $2$. A monotone-class argument extends the formula to all measurable $F\ge0$. By linearity it extends to bounded measurable $F$ of either sign (both sides are then finite, by the last claim). For $F\equiv1$ it gives the last claim; see \cite[Lemma 1]{harris_many--few_2017} for a general statement.
\end{proof}

\subsection{Additive martingales and extremes}

For $\theta\in\RR$ let $W_\theta(t)=\sum_{u\in\cN(t)}\exp\big(\theta\eta_u(t)-(\beta+\theta^2/2)t\big)$; then $W_0(t)=W_t$.

\begin{lem}[Additive martingales]\label{lem:ext}\leavevmode
    \begin{enumerate}[label=(\alph*)]
        \item almost surely $\limsup_{n\to\infty}\max_{u\in\cN(n)}|\eta_u(n)|/n\le\sqrt{2\beta}$;
        \item almost surely, for every $a>0$, $e^{-\beta t}\#\{u\in\cN(t):\eta_u(t)\ge at\}\to0$ and $e^{-\beta t}\#\{u\in\cN(t):\eta_u(t)\le -at\}\to0$;
        \item for each fixed $\theta$ with $|\theta|<\sqrt{2\beta}$, almost surely $W_\theta(t)$ converges, also in $L^1$, to a limit $W_\theta(\infty)>0$; in particular $\EE W_\theta(\infty)=1$ and $W_\theta(t)=\EE[W_\theta(\infty)\mid\cF_t]$.
    \end{enumerate}
\end{lem}

\begin{proof}
    (a) By \eqref{eq:many-to-one}, $\EE\#\{u\in\cN(n):|\eta_u(n)|\ge(\sqrt{2\beta}+\eps)n\}\le2e^{\beta n-(\sqrt{2\beta}+\eps)^2n/2}$, which is summable; apply Borel--Cantelli.
    (b) Almost surely $\sup_tW_\theta(t)<\infty$ for all rational $\theta$ simultaneously, since each $W_\theta$ is a non-negative martingale. Given $a>0$, choose a rational $\theta\in(0,\min(2a,\sqrt{2\beta}))$; then $e^{-\beta t}\#\{u:\eta_u(t)\ge at\}\le e^{-\theta(a-\theta/2)t}W_\theta(t)\to0$. This holds for all $a>0$ on one event. The other half is symmetric.
    (c) Consider the branching random walk formed by the generations $\cN(n)$, $n\in\NN$, in which the children of $u\in\cN(n)$ are its descendants in $\cN(n+1)$ with displacements $X_v=-(\eta_v(n+1)-\eta_u(n))$. In the notation of Lyons \cite{lyons_simple_1997} with $\alpha=\theta$, $\langle\alpha,\mathcal L\rangle=\sum_{v\in\cN(1)}e^{\theta\eta_v(1)}$, $m(\alpha)=e^{\beta+\theta^2/2}$ by \eqref{eq:many-to-one}, and $W_n(\alpha)=W_\theta(n)$. Conditionally on the genealogy each $\eta_v(1)$ is $N(0,1)$, so $\EE\langle\alpha,\mathcal L\rangle^2\le\EE\big[|\cN(1)|\sum_ve^{2\theta\eta_v(1)}\big]=e^{2\theta^2}\EE|\cN(1)|^2<\infty$, and the $L\log L$ condition holds. The derivative of $m$ satisfies $\alpha m'(\alpha)/m(\alpha)=\theta^2<\beta+\theta^2/2=\log m(\alpha)$ because $\theta^2<2\beta$ (here $m'$ is the derivative of $m$, with the sign convention of \cite[(3)]{lyons_simple_1997}, where the spine displacement has mean $-m'(\alpha)/m(\alpha)$). By Biggins' theorem as stated in \cite{lyons_simple_1997} (see also \cite{biggins_martingale_1977}), $\EE W_\theta(\infty)=1$ along integer times and $\PP(W_\theta(\infty)=0)$ equals the extinction probability, which is $0$. Uniform integrability along integers gives $W_\theta(n)=\EE[W_\theta(\infty)\mid\cF_n]$, and then for $t\in[n,n+1]$, $W_\theta(t)=\EE[W_\theta(n+1)\mid\cF_t]=\EE[W_\theta(\infty)\mid\cF_t]$.
\end{proof}

\subsection{Path regularity and endpoints}\label{sec:reg}

\begin{lem}[Regularity]\label{lem:reg}
    Let $\varrho_n=2\sqrt{(\beta+1)n}$. Almost surely there is $n_0$ such that for all $n\ge n_0$, all $u\in\cN(n+1)$ and all $t\in[n,n+1]$,
    \begin{equation*}
        |\eta_u(t)-\eta_u(n)|\le\varrho_n\qquad\text{and}\qquad|X_u(t)-X_u(n)|\le n\,e^{\varrho_n}\,Y_u(n).
    \end{equation*}
    Consequently, for every ray $\xi$ with $\liminf_n(-\log Y_\xi(n))/n>0$: $Y_\xi(t)\to0$, $X_\xi(t)$ converges to a limit $\Phi(\xi)\in\bdr$, $z_\xi(t)\to\Phi(\xi)$ in $\overline\HH$, and $|\Phi(\xi)-X_\xi(n)|\le\sum_{k\ge n}k\,e^{\varrho_k}\,Y_\xi(k)$ for $n\ge n_0$.
\end{lem}

\begin{proof}
    Since $\PP(\sup_{[0,1]}|B|>x)\le4e^{-x^2/2}$, by \eqref{eq:many-to-one} the expected number of $u\in\cN(n+1)$ violating the first bound is at most $4e^{\beta(n+1)}e^{-2(\beta+1)n}$, which is summable. Given the $\eta$-tree, $X_u(\cdot)-X_u(n)$ on $[n,n+1]$ is a Brownian motion run with the clock $\int_n^\cdot Y_u^2$, so $\PP(\sup_{[n,n+1]}|X_u-X_u(n)|>n(\int_n^{n+1}Y_u^2)^{1/2}\mid\eta)\le4e^{-n^2/2}$, and the union over $\cN(n+1)$ has summable expectation. On the first event $Y_u(t)\le Y_u(n)e^{\varrho_n}$ on $[n,n+1]$. Borel--Cantelli gives $n_0$. If $Y_\xi(k)\le e^{-\delta k}$ for large $k$, then $\sum_kke^{\varrho_k}Y_\xi(k)<\infty$, which gives the remaining claims.
\end{proof}

\emph{Horizontal block increments.} For $n\in\NN$ and $v\in\cN(n+1)$ let $\delta_{v,n}=\sup_{t\in[n,n+1]}|X_v(t)-X_v(n)|$ and $m_{v,n}=\sup_{t\in[n,n+1]}\ell_v(t)$. Given the $\eta$-tree, $X_v(\cdot)-X_v(n)$ on $[n,n+1]$ is a Brownian motion run with the clock $\int_n^\cdot Y_v^2$, so for $p>0$
\begin{equation}\label{eq:incr}
    \EE\big[\delta_{v,n}^p\,\big|\,\eta\big]\le C_p\Big(\int_n^{n+1}Y_v^2\Big)^{p/2}\le C_p\,e^{p\,m_{v,n}},\qquad C_p=\EE\sup_{r\le1}|H_r|^p ,
\end{equation}
and the same holds for a single particle, with $\delta_n=\sup_{[n,n+1]}|X_t-X_n|$ and $m_n=\sup_{[n,n+1]}\ell$. If $w$ is alive at time $t\in[n,n+1]$ and $v\in\cN(n+1)$ is a descendant of $w$, then $|X_w(t)-X_w(n)|\le\delta_{v,n}$. Consequently, if $u\in\cN(m)$ and $w$ is a descendant of $u$ alive at time $t\in[n,n+1]$, $n\ge m$, then for a descendant $v\in\cN(n+1)$ of $w$ with ancestors $v_k\in\cN(k+1)$,
\begin{equation}\label{eq:chain}
    |X_w(t)-X_u(m)|\le\sum_{k=m}^n\delta_{v_k,k}.
\end{equation}

\subsection{Local dimensions and densities}

For a finite Borel measure $\nu$ on $\bdr$ (or on $\partial\HH$ with $\nu(\{\infty\})=0$) let $\lD\nu(x)=\liminf_{r\to0}\nu(B(x,r))/2r$ and $\uD\nu(x)=\limsup_{r\to0}\nu(B(x,r))/2r$, and write $\nu=h\,\Leb+\nu_\perp$ for its Lebesgue decomposition.

\begin{lem}[Densities and dimensions]\label{lem:diff}
    Let $\nu$ be a finite Borel measure on $\bdr$.
    \begin{enumerate}[label=(\alph*)]
        \item For Lebesgue-almost every $x$, $\uD\nu(x)<\infty$ and $\lim_{r\to0}\nu(B(x,r))/2r=h(x)$.
        \item If $\lD\nu(x)<\infty$ for $\nu$-almost every $x$, then $\nu\ll\Leb$.
        \item If $\nu\ll\Leb$, then $\ldim_\nu(x)=\udim_\nu(x)=1$ for $\nu$-almost every $x$.
        \item If $\udim_\nu(x)<1$ for $\nu$-almost every $x$, then $\nu\perp\Leb$.
        \item If $A\subset\bdr$, $\nu(A)>0$ and $\ldim_\nu\ge\alpha$ on $A$, then $\dimH A\ge\alpha$. If $\udim_\nu\le\alpha$ $\nu$-almost everywhere, then $\nu(\bdr\setminus A)=0$ for a Borel set $A$ with $\dimH A\le\alpha$.
        \item If $\nu_1\le\nu_2$ are finite Borel measures on $\bdr$, then $\ldim_{\nu_2}(x)\ge\ldim_{\nu_1}(x)$ for $\nu_1$-almost every $x$.
    \end{enumerate}
\end{lem}

\begin{proof}
    (a) is the Lebesgue differentiation theorem for measures, see \cite[Chapter 2]{mattila_geometry_1995} or \cite[Chapter 7]{rudin_real_1987}.
    (b) Let $A_k=\{x:\lD\nu(x)<k\}$ and let $E\subset A_k$ be a Borel set with $\Leb(E)=0$. For an open $U\supset E$, every $x\in E$ is the centre of arbitrarily small closed balls $B\subset U$ with $\nu(B)<(k+1)\Leb(B)$ (shrink the radius of an open ball with $\nu(B(x,r))<2kr$ slightly). By the Besicovitch--Vitali covering theorem for Radon measures \cite[Chapter 2]{mattila_geometry_1995} there are disjoint such balls $B_i$ with $\nu(E\setminus\bigcup_iB_i)=0$. Hence $\nu(E)\le\sum_i\nu(B_i)\le(k+1)\sum_i\Leb(B_i)\le(k+1)\Leb(U)$, and taking the infimum over $U$ gives $\nu(E)=0$. Thus $\nu|_{A_k}\ll\Leb$ for every $k$, and $\nu(\bdr\setminus\bigcup_kA_k)=0$.
    (c) $h>0$ $\nu$-almost everywhere, and by (a) $\nu(B(x,r))/2r\to h(x)\in(0,\infty)$ for $\nu$-almost every $x$.
    (d) If $\udim_\nu(x)<1$, then $\nu(B(x,r))\ge r^{1-\delta}$ for some $\delta>0$ and all small $r$, so $\uD\nu(x)=\infty$. By (a) the set of such $x$ is Lebesgue-null, so $\nu_{\rm ac}=h\,\Leb$ gives it zero mass; since it carries $\nu$, $h=0$ almost everywhere.
    (e) Fix $\eps>0$. There are $r_0>0$ and $A'\subset A$ with $\nu(A')>0$ such that $\nu(B(x,r))\le r^{\alpha-\eps}$ for $x\in A'$ and $r<r_0$. If $U$ meets $A'$ in a point $x$ and $|U|<r_0/2$, then $\nu|_{A'}(U)\le\nu(B(x,2|U|))\le(2|U|)^{\alpha-\eps}$, so the mass distribution principle \cite[Principle 4.2]{falconer_fractal_2003} gives $\dimH A'\ge\alpha-\eps$. For the second claim, let $A_{\eps,r_0,R}=\{x\in[-R,R]:\nu(B(x,r))\ge r^{\alpha+\eps}\ \forall r<r_0\}$. For $r<r_0$, a maximal $r$-separated subset $\{x_i\}$ of $A_{\eps,r_0,R}$ has at most $\nu(\bdr)(r/2)^{-\alpha-\eps}$ elements, since the balls $B(x_i,r/2)$ are disjoint, and the balls $B(x_i,r)$ cover $A_{\eps,r_0,R}$; hence $\mathcal H^{\alpha+2\eps}(A_{\eps,r_0,R})=0$. For fixed $\eps$, the set $\{\udim_\nu\le\alpha\}$ is contained in $U_\eps=\bigcup_{r_0,R}A_{\eps,r_0,R}$, the union over rational $r_0$ and integer $R$, and $\dimH U_\eps\le\alpha+2\eps$. Hence $A=\bigcap_{j}U_{1/j}$ is a Borel set with $\nu(\bdr\setminus A)=0$ and $\dimH A\le\alpha$.
    (f) Fix $\eps>0$ and let $E_k=\{x:\nu_1(B(x,e^{-k}))<e^{-\eps k}\nu_2(B(x,e^{-k}))\}$. For a maximal $e^{-k}$-separated subset $\{x_i\}$ of $E_k$, the balls $B(x_i,e^{-k})$ cover $E_k$ and every point lies in at most two of them, so the outer measure of $E_k$ under $\nu_1$ is at most $\sum_i\nu_1(B(x_i,e^{-k}))\le e^{-\eps k}\sum_i\nu_2(B(x_i,e^{-k}))\le2e^{-\eps k}\nu_2(\bdr)$. By the Borel--Cantelli lemma, $\nu_1$-almost every $x$ lies in only finitely many $E_k$, and at such $x$, $\nu_2(B(x,e^{-k}))\le e^{\eps k}\nu_1(B(x,e^{-k}))$ for large $k$; by monotonicity in $r$ this gives $\ldim_{\nu_2}(x)\ge\ldim_{\nu_1}(x)-\eps$. Let $\eps\downarrow0$ along a sequence.
\end{proof}

\section{Branching measures and the spine}\label{sec:spine}

For a fixed tilt $\theta$ we size-bias the process by the branching measure $m_\theta$, whose typical rays have velocity $\theta$. Under the size-biased measure a typical ray becomes a spine with drift $\theta$ (Lemma~\ref{lem:spine}), and, for $\theta<c$, the mass that $M^\theta=\Phi_*m_\theta$ gives to a small ball around the spine's endpoint is a sum over the subtrees grafted onto the spine, with an explicit conditional mean (Lemma~\ref{lem:decomp}). Proposition~\ref{prop:key} turns this into two-sided bounds on local dimensions, and Proposition~\ref{prop:crit} treats the borderline case $f(s)=1$.

\subsection{Branching measures}\label{sec:measures}

For $|\theta|<\sqrt{2\beta}$ the \emph{branching measure} $m_\theta$ on $\partial\cT$ is the measure with
\begin{equation*}
    m_\theta([u])=e^{\theta\eta_u(t)-(\beta+\theta^2/2)t}\,W^{(u)}_\theta(\infty),\qquad u\in\cN(t),\ t\ge0 .
\end{equation*}
These cylinder masses are almost surely consistent for all $u$ simultaneously, since $W^{(u)}_\theta(\infty)$ satisfies the branching identity at the death time of $u$, so $m_\theta$ is a finite measure on the compact space $\partial\cT$ of total mass $W_\theta(\infty)$. For $\theta<c$ we will see in Lemma~\ref{lem:decomp} that $m_\theta$-almost every ray has velocity $\theta$, that is, speed $c-\theta>0$, so that the endpoint map $\Phi$ of Lemma~\ref{lem:reg} is defined $m_\theta$-almost everywhere. For $\theta<c$ we set
\begin{equation*}
    M^\theta=\Phi_*m_\theta,\qquad \mu^{s}=M^{c-s}/W_{c-s}(\infty)\quad\text{for } s>0,\ |s-c|<\sqrt{2\beta},
\end{equation*}
and $M_\infty=M^0$, so that $M_\infty(\bdr)=W$ and $\mu^c=M_\infty/W$. We call $M^\theta$ the \emph{unnormalised measure at tilt $\theta$}; $M_\infty$ is the unnormalised limit measure.

\subsection{The Peyri\`ere measure}

For $|\theta|<\sqrt{2\beta}$ the measure
\begin{equation*}
    \QQ_\theta(d\omega,d\xi)=\PP(d\omega)\,m^\omega_\theta(d\xi)
\end{equation*}
on pairs (process, ray) is a probability measure by Lemma~\ref{lem:ext}(c). Its $\omega$-marginal is $W_\theta(\infty)\,d\PP\ll\PP$, so $\PP$-almost sure properties of the process hold $\QQ_\theta$-almost surely. Along the ray $\xi$ write $\eta_\xi(t)$, $H_\xi(t)$, $Y_\xi(t)$, $X_\xi(t)$, and let $0<\tau_1<\tau_2<\dots$ be the times at which $\xi$ branches. At time $\tau_i$ the member of $\xi$ is replaced by two children, one of which continues $\xi$; the subtree of the other child, recorded in the rescaled coordinates of $z_\xi(\tau_i)$ and with $\eta$ shifted by $\eta_\xi(\tau_i)$, is denoted $\cT_i$.

\begin{lem}[Spine]\label{lem:spine}
    Let $|\theta|<\sqrt{2\beta}$. Under $\QQ_\theta$:
    \begin{enumerate}[label=(\roman*)]
        \item $(\eta_\xi(t))_{t\ge0}$ is a Brownian motion with drift $\theta$ and $(H_\xi(t))_{t\ge0}$ is an independent standard Brownian motion;
        \item $(\tau_i)_{i\ge1}$ is a Poisson process of rate $2\beta$, independent of (i);
        \item conditionally on (i) and (ii), the subtrees $\cT_i$, $i\ge1$, are independent with law $\PP$;
        \item for every $t\ge0$, the subtree of $\xi_t$ in the rescaled coordinates of $z_\xi(t)$, together with the ray $(\xi_{t+r})_{r\ge0}$, has law $\QQ_\theta$.
    \end{enumerate}
    We write $\cS$ for the $\sigma$-field generated by (i) and (ii).
\end{lem}

This description is standard; it goes back to Chauvin and Rouault \cite{chauvin_kpp_1988}, and a general version is \cite[Lemma 6.7]{hardy_spine_2006} (numbering of the arXiv version). For completeness we include the short proof in our setting.

\begin{proof}
    Let $\widetilde\QQ$ be the law of a pair (process, ray) constructed by (i)--(iii): run the ray according to (i), branch it at the times (ii), let the child continuing the ray be chosen by a fair coin, and attach independent copies of the process at the branching points as in (iii). Let $\widehat\PP$ be the law obtained by the same construction with drift $0$ in (i) and rate $\beta$ in (ii). Under $\widehat\PP$, the process (forgetting the ray) is a BBM with drift parameter $c$, i.e.\ has law $\PP$, because the spine is itself a ray of such a process; and, given the process, the ray is chosen by fair coin flips at its branching points, so that $\widehat\PP(A\cap\{\xi_t=u\})=\EE\big[\II_A\II_{\{u\in\cN(t)\}}2^{-n_t(u)}\big]$ for $A\in\cF_t$, where $n_t(u)$ is the number of branching events on the ancestral path of $u$ before $t$. The laws $\widetilde\QQ$ and $\widehat\PP$ differ only in the law of the spine data (i)--(ii), and the conditional law of everything else given the spine data is the same. By the Cameron--Martin theorem and the likelihood ratio of Poisson processes, on $\cF_t\vee\sigma(\xi_t)$,
    \begin{equation*}
        \frac{d\widetilde\QQ}{d\widehat\PP}=e^{\theta\eta_\xi(t)-\theta^2t/2}\cdot2^{n_t(\xi_t)}e^{-\beta t}.
    \end{equation*}
    Hence $\widetilde\QQ(A\cap\{\xi_t=u\})=\EE\big[\II_A\II_{\{u\in\cN(t)\}}e^{\theta\eta_u(t)-(\beta+\theta^2/2)t}\big]$. On the other hand, since $W^{(u)}_\theta(\infty)$ is independent of $\cF_t$ with mean $1$ (Lemma~\ref{lem:ext}(c)),
    \begin{equation*}
        \QQ_\theta(A\cap\{\xi_t=u\})=\EE\big[\II_A\,m_\theta([u])\big]=\EE\big[\II_A\II_{\{u\in\cN(t)\}}e^{\theta\eta_u(t)-(\beta+\theta^2/2)t}\big].
    \end{equation*}
    The events $A\cap\{\xi_t=u\}$, $A\in\cF_t$, $t\ge0$, $u$ a label, form a $\pi$-system generating the $\sigma$-field on pairs (process, ray), so $\QQ_\theta=\widetilde\QQ$. Part (iv) follows from (i)--(iii), the independence of the increments in (i) and the memorylessness of the Poisson process in (ii).
\end{proof}

\subsection{Spine decomposition}

\begin{lem}[Spine decomposition]\label{lem:decomp}
    Let $|\theta|<\sqrt{2\beta}$ with $\theta<c$, and put $s=c-\theta$ and
    \begin{equation*}
        \kappa=\beta-\tfrac{\theta^2}{2}>0,\qquad\text{so that}\qquad \frac\kappa s=f(s).
    \end{equation*}
    Under $\QQ_\theta$, almost surely:
    \begin{enumerate}[label=(\roman*)]
        \item $\eta_\xi(t)=\theta t+o(t)$, so $\xi$ has velocity $\theta$ and speed $s$; $\Phi(\xi)=\int_0^\infty Y_\xi\,dH_\xi$ has law $\pi_s$; and $V_i:=(\Phi(\xi)-X_\xi(\tau_i))/Y_\xi(\tau_i)$ is $\cS$-measurable, with law $\pi_s$ conditionally on $(\tau_j)_{j\ge1}$.
        \item With $w_i=\exp\big(\theta\eta_\xi(\tau_i)-(\beta+\theta^2/2)\tau_i\big)=e^{-\kappa\tau_i+o(\tau_i)}$ and $S_i(x)=X_\xi(\tau_i)+Y_\xi(\tau_i)x$,
        \begin{equation*}
            M^\theta=\sum_{i\ge1}w_i\,(S_i)_*M^{\theta,(i)},
        \end{equation*}
        where $M^{\theta,(i)}$ is the measure $M^\theta$ built from $\cT_i$. Conditionally on $\cS$ the $M^{\theta,(i)}$ are independent with the $\PP$-law of $M^\theta$, and $\EE M^\theta=\pi_s$.
        \item Consequently, for every $r>0$,
        \begin{equation*}
            \EE_{\QQ_\theta}\big[M^\theta(B(\Phi(\xi),r))\mid\cS\big]=\sum_iw_i\,\pi_s\big(B(V_i,r/Y_\xi(\tau_i))\big)\le\sum_iw_i\min\Big(1,\frac{2a_s\,r}{Y_\xi(\tau_i)}\Big).
        \end{equation*}
    \end{enumerate}
\end{lem}

\begin{proof}
    (i) The first claim is the law of large numbers for Brownian motion. Since $\log Y_\xi(t)=\eta_\xi(t)-ct$ is a Brownian motion with drift $-s$ and $H_\xi$ is independent, Lemma~\ref{lem:reg} identifies the pathwise endpoint with the stochastic integral, whose law is $\pi_s$. $V_i$ is the same functional applied to the increments of $(\eta_\xi,H_\xi)$ after $\tau_i$, which are independent of the Poisson process.

    (ii) The set $\partial\cT\setminus\{\xi\}$ is the disjoint union over $i$ of the sets of rays through the sibling born at $\tau_i$. For $v$ in that subtree at time $t$, $m_\theta([v])=w_i\,e^{\theta(\eta_v(t)-\eta_\xi(\tau_i))-(\beta+\theta^2/2)(t-\tau_i)}W^{(v)}_\theta(\infty)$, which is $w_i$ times the mass of the corresponding cylinder under the measure $m_\theta$ of $\cT_i$; endpoints transform by $S_i$. It remains to show $m_\theta(\{\xi\})=0$. We have $m_\theta(\{\xi\})\le m_\theta([\xi_t])=w(t)\,W^{(\xi_t)}_\theta(\infty)$ with $w(t)=e^{\theta\eta_\xi(t)-(\beta+\theta^2/2)t}=e^{-\kappa t+o(t)}\to0$, and by Lemma~\ref{lem:spine}(iv) the law of $W^{(\xi_t)}_\theta(\infty)$ under $\QQ_\theta$ does not depend on $t$ and is concentrated on $[0,\infty)$. So $m_\theta([\xi_t])\to0$ in probability; it is non-increasing in $t$, hence tends to $0$ almost surely. Finally $\EE M^\theta(A)=\QQ_\theta(\Phi(\xi)\in A)=\pi_s(A)$ by (i). The identity $w_i=e^{-\kappa\tau_i+o(\tau_i)}$ follows from (i), and $\kappa>0$ since $\theta^2<2\beta$.

    (iii) Tonelli and conditional independence, $S_i^{-1}B(\Phi(\xi),r)=B(V_i,r/Y_\xi(\tau_i))$, and \eqref{eq:cauchybound}.
\end{proof}

\begin{lem}[Transfer]\label{lem:transfer}
    If $\mathcal P(\omega,\xi)$ is a jointly measurable property with $\QQ_\theta(\mathcal P)=1$, then almost surely $m_\theta(\{\xi:\mathcal P(\omega,\xi)\text{ fails}\})=0$. In particular, if $\mathcal P(\omega,x)$ is a jointly measurable property of points $x\in\bdr$ with $\QQ_\theta(\mathcal P(\omega,\Phi(\xi)))=1$, then almost surely $M^\theta(\{x:\mathcal P(\omega,x)\text{ fails}\})=0$.
\end{lem}

\begin{proof}
    $\EE\,m_\theta(\{\xi:\neg\mathcal P(\omega,\xi)\})=\QQ_\theta(\neg\mathcal P)=0$, and $M^\theta=\Phi_*m_\theta$.
\end{proof}

The lemma turns a $\QQ_\theta$-almost sure statement about $M^\theta$ near $\Phi(\xi)$ into a statement valid at $m_\theta$-almost every ray, that is, at $\mu^{c-\theta}$-almost every point.

\subsection{The key estimate}

\begin{prop}[Key estimate]\label{prop:key}
    Let $|\theta|<\sqrt{2\beta}$ with $\theta<c$, and let $s=c-\theta$ and $\kappa=\beta-\theta^2/2$, so that $\kappa/s=f(s)$. Then $\QQ_\theta$-almost surely, with $x=\Phi(\xi)$:
    \begin{enumerate}[label=(\alph*)]
        \item $\ldim_{M^\theta}(x)\ge\min(f(s),1)$;
        \item $\udim_{M^\theta}(x)\le f(s)$;
        \item if $f(s)>1$, then $\EE_{\QQ_\theta}[\lD M^\theta(x)\mid\cS]<\infty$; in particular $\lD M^\theta(x)<\infty$.
    \end{enumerate}
\end{prop}

\begin{proof}
    Write $Y_i=Y_\xi(\tau_i)$. Fix $\eps\in(0,\min(s,\kappa)/4)$. By Lemma~\ref{lem:decomp}(i), the law of large numbers for Brownian motion and for the Poisson process, there is an $\cS$-measurable random variable $C<\infty$ such that for all $i$ and $T\ge0$
    \begin{equation}\label{eq:spinectl}
    \begin{gathered}
        C^{-1}e^{-(\kappa+\eps)\tau_i}\le w_i\le Ce^{-(\kappa-\eps)\tau_i},\qquad C^{-1}e^{-(s+\eps)\tau_i}\le Y_i\le Ce^{-(s-\eps)\tau_i},\\
        \#\{i:\tau_i\le T\}\le C(1+T),\qquad|V_i|\le Ce^{\eps\tau_i}.
    \end{gathered}
    \end{equation}
    For the last bound, fix $p\in(0,2s)$; by Lemma~\ref{lem:decomp}(i), Campbell's formula and Lemma~\ref{lem:harm}, $\sum_i\QQ_\theta(|V_i|>e^{\eps\tau_i})\le\int|\zeta|^p\pi_s(d\zeta)\int_0^\infty2\beta e^{-p\eps\tau}\,d\tau<\infty$, and Borel--Cantelli applies.

    (a) Let $r\in(0,1)$, $L=\log(1/r)$ and $T=L/(s+\eps)$; by \eqref{eq:spinectl}, $T$ is about the time at which the spine reaches height $r$. In the conditional mean, subtrees born before $T$ contribute at most $2a_sw_ir/Y_i$ each, and later ones at most $w_i$. By Lemma~\ref{lem:decomp}(iii) and \eqref{eq:spinectl}, with $C'$ an $\cS$-measurable constant that may change from line to line,
    \begin{equation*}
        \EE\big[M^\theta(B(x,r))\mid\cS\big]\le C'\Big[\sum_{\tau_i>T}e^{-(\kappa-\eps)\tau_i}+r\sum_{\tau_i\le T}e^{(s-\kappa+2\eps)\tau_i}\Big]\le C'(1+L)\Big(e^{-(\kappa-\eps)T}+r+r\,e^{(s-\kappa+2\eps)T}\Big),
    \end{equation*}
    where we used $\sum_{\tau_i>T}e^{-b\tau_i}\le\sum_{k\ge\lfloor T\rfloor}C(k+2)e^{-bk}$ for $b>0$. Since $e^{-(\kappa-\eps)T}=r\,e^{(s-\kappa+2\eps)T}=r^{(\kappa-\eps)/(s+\eps)}$, the right-hand side is at most $C'(1+L)r^{a_\eps}$ with $a_\eps=\min((\kappa-\eps)/(s+\eps),1)$. Let $r_n=2^{-n}$ and $0<\eps'<a_\eps$. The conditional Markov inequality gives $\QQ_\theta(M^\theta(B(x,r_n))>r_n^{a_\eps-\eps'}\mid\cS)\le C'(1+n)2^{-n\eps'}$, which is summable, so almost surely $M^\theta(B(x,r_n))\le r_n^{a_\eps-\eps'}$ for all large $n$. For $r\in[r_{n+1},r_n]$ this gives $M^\theta(B(x,r))\le r_n^{a_\eps-\eps'}\le(2r)^{a_\eps-\eps'}$. Let $\eps,\eps'\downarrow0$ along a sequence.

    (b) Since $\EE M^\theta(B(0,1))=\pi_s((-1,1))>0$, there is $\delta>0$ with $p_0:=\PP(M^\theta(B(0,1))\ge\delta)>0$. Conditionally on $\cS$, the events $E_i=\{M^{\theta,(i)}(B(0,1))\ge\delta\}$ are independent with probability $p_0$. Let $I_n=\{i:\tau_i\in[n,(1+\eps)n]\}$; by the law of large numbers for the Poisson process, $\#I_n\ge\beta\eps n$ for large $n$, and since $\sum_n(1-p_0)^{\beta\eps n}<\infty$, almost surely for all large $n$ there is $i\in I_n$ with $E_i$. For such $i$, using \eqref{eq:spinectl},
    \begin{equation*}
        S_i(B(0,1))=B(X_\xi(\tau_i),Y_i)\subset B\big(x,Y_i(1+|V_i|)\big)\subset B(x,r_n),\qquad r_n:=e^{-(s-3\eps)n},
    \end{equation*}
    for large $n$, and hence $M^\theta(B(x,r_n))\ge w_iM^{\theta,(i)}(B(0,1))\ge\delta C^{-1}e^{-(\kappa+\eps)(1+\eps)n}$. For $r\in[r_{n+1},r_n]$,
    \begin{equation*}
        \frac{\log M^\theta(B(x,r))}{\log r}\le\frac{(\kappa+\eps)(1+\eps)(n+1)+O(1)}{(s-3\eps)n}.
    \end{equation*}
    Let $n\to\infty$ and then $\eps\downarrow0$.

    (c) By Lemma~\ref{lem:decomp}(iii) and \eqref{eq:spinectl}, for $2\eps<\kappa-s$,
    \begin{equation*}
        \EE\Big[\frac{M^\theta(B(x,r))}{2r}\,\Big|\,\cS\Big]\le a_s\sum_i\frac{w_i}{Y_i}\le C'\sum_ie^{-(\kappa-s-2\eps)\tau_i}<\infty
    \end{equation*}
    uniformly in $r$. Apply the conditional Fatou lemma along $r_n\to0$.
\end{proof}

\subsection{Critical singularity}

\begin{prop}[Critical singularity]\label{prop:crit}
    Let $|\theta|<\sqrt{2\beta}$ with $\theta<c$, put $s=c-\theta$, and suppose that $f(s)=1$, that is, $\kappa=\beta-\theta^2/2=s$. Then $M^\theta\perp\Leb$ almost surely.
\end{prop}

\begin{proof}
    We work under $\QQ_\theta$ and write $\eta_\xi(t)=\theta t+\widetilde B(t)$, so that $Y_\xi(t)=e^{\widetilde B(t)-st}$, $w_i=e^{\theta\widetilde B(\tau_i)-\kappa\tau_i}$ and, since $\kappa=s$,
    \begin{equation*}
        \frac{w_i}{Y_\xi(\tau_i)}=\exp\big((\theta-1)\widetilde B(\tau_i)\big).
    \end{equation*}
    Suppose that $\PP(M^\theta_{\rm ac}\neq0)>0$, where $M^\theta_{\rm ac}$ is the absolutely continuous part. By Lemma~\ref{lem:diff}(a), $\lD M^\theta=dM^\theta_{\rm ac}/dx$ Lebesgue-almost everywhere, so by Fubini there is $\eps>0$ such that $g(v):=\PP(\lD M^\theta(v)\ge\eps)$ satisfies $\int g\,dv>0$. Choose $g_0>0$ such that $G=\{g\ge g_0\}$ has positive Lebesgue measure; then $\pi_s(G)>0$ since $q_s>0$.

    \emph{Step 1: $\QQ_\theta(\lD M^\theta(\Phi(\xi))=\infty)>0$.} By Lemma~\ref{lem:decomp}(ii), for every finite set $I$ of indices and $r_i'=r/Y_\xi(\tau_i)$,
    \begin{equation*}
        \frac{M^\theta(B(\Phi(\xi),r))}{2r}\ge\sum_{i\in I}\frac{w_i}{Y_\xi(\tau_i)}\cdot\frac{M^{\theta,(i)}(B(V_i,r_i'))}{2r_i'},
    \end{equation*}
    so
    \begin{equation}\label{eq:critseries}
        \lD M^\theta(\Phi(\xi))\ge\sum_{i\ge1}e^{(\theta-1)\widetilde B(\tau_i)}\,\lD M^{\theta,(i)}(V_i).
    \end{equation}
    Let $F_n$ be the event that there is a branching time in $[n,n+1]$, that for the first such time $\tau_{i_n}$ we have $(\theta-1)\widetilde B(n)\ge0$, $|(\theta-1)(\widetilde B(\tau_{i_n})-\widetilde B(n))|\le1$ and $V_{i_n}\in G$, and that $\lD M^{\theta,(i_n)}(V_{i_n})\ge\eps$. The sign condition depends only on the spine before $n$ and has probability at least $\frac12$. By the strong Markov property at $\tau_{i_n}$, the conditions on the Poisson process and the spine increments on $[n,\tau_{i_n}]$, and the increments after $\tau_{i_n}$, which determine $V_{i_n}$, are independent of the past before $n$, and their joint probability $p_2>0$ does not depend on $n$. Given $\cS$, the last condition has probability $g(V_{i_n})\ge g_0$. Hence $\QQ_\theta(F_n)\ge\frac12p_2g_0$ for all $n$, and by the reverse Fatou lemma $\QQ_\theta(F_n\text{ infinitely often})\ge\frac12p_2g_0>0$. On this event the right-hand side of \eqref{eq:critseries} has infinitely many terms at least $e^{-1}\eps$, so it is infinite.

    \emph{Step 2: a zero-one law.} Let $E=\{\lD M^\theta(\Phi(\xi))=\infty\}$. For $k\in\NN$ let the block $\mathcal B_k$ consist of the increments of $(\eta_\xi,H_\xi)$ on $[k,k+1)$, the Poisson points in $[k,k+1)$, and the subtrees $\cT_i$ with $\tau_i\in[k,k+1)$, recorded in their own rescaled coordinates and without their genealogical labels, listed in the order of their birth times within $[k,k+1)$. By Lemma~\ref{lem:spine} the blocks are independent.

    (a) \emph{$E$ coincides with an event determined after time $n$.} For $n\in\NN$ decompose at the cylinder $[\xi_n]$:
    \begin{equation*}
        M^\theta=\sum_{\tau_i\le n}w_i(S_i)_*M^{\theta,(i)}+w(n)\,(S_{\xi_n})_*M^{\theta,[n]},
    \end{equation*}
    where $M^{\theta,[n]}$ is the measure of the subtree of $\xi_n$ in its rescaled coordinates. For each $i$, since $V_i$ has a density and is independent of $M^{\theta,(i)}$,
    \begin{equation*}
        \QQ_\theta\big(\uD M^{\theta,(i)}(V_i)=\infty\big)=\EE\,\pi_s\{v:\uD M^\theta(v)=\infty\}=0
    \end{equation*}
    by Lemma~\ref{lem:diff}(a). The first sum has finitely many terms. Since $\liminf(a_r+b_r)\le\limsup a_r+\liminf b_r$ and $b_r\le a_r+b_r$, the event $E$ coincides up to a null set with $E_n=\{\lD M^{\theta,[n]}(V(n))=\infty\}$, where $V(n)=(\Phi(\xi)-X_\xi(n))/Y_\xi(n)$.

    (b) \emph{$E_n$ is measurable with respect to $\sigma(\mathcal B_k:k\ge n)$}: the positions, heights and weights of the siblings born after $n$, relative to $z_\xi(n)$, and $V(n)$ are functions of the spine increments after $n$.

    (c) \emph{Zero--one law.} Let $E^*=\limsup_nE_n$. Then $E^*$ belongs to the tail $\sigma$-field of $(\mathcal B_k)_k$, and $\QQ_\theta(E\,\triangle\,E^*)=0$ because $\QQ_\theta(E\,\triangle\,E_n)=0$ for every $n$. By Kolmogorov's zero-one law, $\QQ_\theta(E)=\QQ_\theta(E^*)\in\{0,1\}$, and by Step 1, $\QQ_\theta(E)=1$.

    \emph{Step 3.} By Lemma~\ref{lem:transfer}, almost surely $\lD M^\theta=\infty$ $M^\theta$-almost everywhere. But on the event $\{M^\theta_{\rm ac}\neq0\}$, which has positive probability, Lemma~\ref{lem:diff}(a) gives $\lD M^\theta=dM^\theta_{\rm ac}/dx<\infty$ on a set of positive $M^\theta_{\rm ac}$-measure. This contradiction shows $M^\theta_{\rm ac}=0$ almost surely.
\end{proof}

\begin{remark}
    The mechanism is visible in \eqref{eq:critseries}: a density of $M^\theta$ at a typical point would dominate a series whose terms do not decay, because $\log(w_i/Y_\xi(\tau_i))=(s-\kappa)\tau_i+(\theta-1)\widetilde B(\tau_i)$ is a random walk without drift, hence recurrent, exactly when $\kappa=s$. The proof does not use any a priori dichotomy between singular and absolutely continuous measures.
\end{remark}

\section{The limit measure: proof of Theorem \ref{thm:measure}(1)--(3)}\label{sec:limitmeasure}

We first show that $\mu_t$ converges to $\mu_\infty=M_\infty/W$ (Section~\ref{sec:constr}). Proposition~\ref{prop:fixed} applies Section~\ref{sec:spine} to $M^\theta$ for one $\theta$ at a time: $\theta=0$ gives Theorem~\ref{thm:measure}(1), (2), and general $\theta$ gives the fixed-speed facts about $\mu^s$ and $\Lambda_s$ that Sections~\ref{sec:speed} and~\ref{sec:limitset} use. Finally, Theorem~\ref{thm:measure}(3) is a computation of the expected squared $L^2$ norm by the many-to-two formula; its converse direction uses a smoothing inequality.

\subsection{Convergence of the empirical measures}\label{sec:constr}

\begin{prop}[Limit measure]\label{prop:constr}\leavevmode
    \begin{enumerate}[label=(\roman*)]
        \item $M_\infty$ is almost surely a finite measure on $\bdr$ of total mass $W$. For bounded Borel $g$ on $\bdr$,
        \begin{equation*}
            \cM_t(g):=e^{-\beta t}\sum_{u\in\cN(t)}\pi^{(c)}_{z_u(t)}(g)=\EE[M_\infty(g)\mid\cF_t]\longrightarrow M_\infty(g)
        \end{equation*}
        almost surely and in $L^2$, and $\EE M_\infty=\pi_c$.
        \item For every $g\in C(\overline\HH)$, almost surely $e^{-\beta t}\sum_{u\in\cN(t)}g(z_u(t))\to\int g\,dM_\infty$ as $t\to\infty$. Consequently $\mu_t\to\mu_\infty:=M_\infty/W$ weakly almost surely, and $\EE\mu_\infty=\pi_c$.
        \item (Many-to-two.) For bounded Borel $f,g$ on $\bdr$,
        \begin{equation*}
            \EE\big[M_\infty(f)M_\infty(g)\big]=2\beta\int_0^\infty e^{-\beta\tau}\,\EE\Big[\pi^{(c)}_{z_\tau}(f)\,\pi^{(c)}_{z_\tau}(g)\Big]\,d\tau,
        \end{equation*}
        where $z_\tau$ is the position of a single particle at time $\tau$.
    \end{enumerate}
\end{prop}

\begin{proof}
    (i) By Lemma~\ref{lem:decomp}(i) with $\theta=0$ and Lemma~\ref{lem:transfer}, $m_0$-almost every ray has speed $c$, so $M_\infty$ is defined and has mass $W$. Decomposing $m_0$ at time $t$,
    \begin{equation}\label{eq:decomp:t}
        M_\infty=\sum_{u\in\cN(t)}e^{-\beta t}(S_u)_*M^{(u)}_\infty,
    \end{equation}
    where the $M^{(u)}_\infty$ are independent of $\cF_t$ and have the law of $M_\infty$. By Lemma~\ref{lem:decomp}(ii) with $\theta=0$, $\EE M_\infty=\pi_c$, so $\EE[(S_u)_*M^{(u)}_\infty(g)\mid\cF_t]=\pi^{(c)}_{z_u(t)}(g)$ and $\EE[M_\infty(g)\mid\cF_t]=\cM_t(g)$. Since $|M_\infty(g)|\le\|g\|_\infty W$ and $W\in L^2$, martingale convergence gives the convergence.

    (ii) Conditionally on $\cF_t$, $M_\infty$ is a sum of independent rescaled copies \eqref{eq:decomp:t}. Comparing $g(z_u(t))$ with the mean of $g$ under the copy rooted at $z_u(t)$ costs the modulus of continuity of $g$ at scale $Y_u(t)$, which is small for all but a negligible fraction of particles. Let $\omega_g$ be the modulus of continuity of $g$ with respect to the chordal metric $d_{\rm ch}$ of the Riemann sphere, which satisfies $d_{\rm ch}(z,w)\le2|z-w|$.

    \emph{Step 1: lattice times.} Fix $h>0$ and let $t\in h\NN$. For $u\in\cN(t)$ and $x\in\bdr$, $|z_u(t)-S_u(x)|=Y_u(t)\,|x-i|\le Y_u(t)(1+|x|)$, where we identify $(x,y)$ with $x+iy$. By \eqref{eq:decomp:t}, and since $M^{(u)}_\infty(\bdr)=W^{(u)}$,
    \begin{equation*}
        \Big|e^{-\beta t}\sum_ug(z_u(t))-M_\infty(g)\Big|\le e^{-\beta t}\sum_uR_u+\Big|e^{-\beta t}\sum_ug(z_u(t))\big(W^{(u)}-1\big)\Big|,
    \end{equation*}
    where $R_u=\int\omega_g\big(2Y_u(t)(1+|x|)\big)M^{(u)}_\infty(dx)$.
    Given $\cF_t$ the summands are independent. The signed sum inside the second term has conditional mean $0$ and conditional variance at most $\|g\|_\infty^2e^{-\beta t}W_t$; since $\EE W_t=1$, Chebyshev's inequality and Borel--Cantelli along $h\NN$ show that it tends to $0$. For the first term, $\EE[R_u\mid\cF_t]=\varphi(Y_u(t))$ with $\varphi(y)=\int\omega_g(2y(1+|x|))\,\pi_c(dx)$, which is non-decreasing, bounded by $2\|g\|_\infty$ and satisfies $\varphi(0+)=0$; the fluctuation $e^{-\beta t}\sum_u(R_u-\varphi(Y_u(t)))$ has conditional variance at most $4\|g\|^2_\infty\EE[W^2]e^{-\beta t}W_t$ and is handled in the same way. Finally, for $\eps\in(0,c)$,
    \begin{equation*}
        e^{-\beta t}\sum_u\varphi(Y_u(t))\le\varphi(e^{-\eps t})W_t+2\|g\|_\infty e^{-\beta t}\#\{u\in\cN(t):\eta_u(t)>(c-\eps)t\}\to0
    \end{equation*}
    by Lemma~\ref{lem:ext}(b).

    \emph{Step 2: all times.} For $t\in[nh,(n+1)h)$ and $v\in\cN(nh)$ let $\cN^{(v)}(r)$ be the set of descendants of $v$ at time $nh+r$. Then
    \begin{equation*}
        \Big|e^{-\beta t}\sum_{u\in\cN(t)}g(z_u(t))-e^{-\beta nh}\sum_{v\in\cN(nh)}g(z_v(nh))\Big|\le e^{-\beta nh}\sum_{v\in\cN(nh)}\Big(\|g\|_\infty Z^v+|\cN^{(v)}(h)|\,\omega_g\big(2Y_v(nh)D^v\big)\Big),
    \end{equation*}
    where $Z^v=\sup_{r\le h}|e^{-\beta r}|\cN^{(v)}(r)|-1|$ and $D^v=\sup_{r\le h}\sup_{u\in \cN^{(v)}(r)}|z^{(v)}_u(r)-i|$ is computed from $\cT^{(v)}$; here we used $|z_u(nh+r)-z_v(nh)|=Y_v(nh)\,|z^{(v)}_u(r)-i|$. The triples $(Z^v,|\cN^{(v)}(h)|,D^v)$ are independent of $\cF_{nh}$, independent of each other, distributed as $(Z,|\cN(h)|,D)$; $Z$ and $|\cN(h)|$ have finite second moments, and $D<\infty$ almost surely. As in Step 1, the right-hand side minus its conditional mean tends to $0$ almost surely, and its conditional mean is $e^{-\beta nh}\sum_v(\|g\|_\infty a_h+\psi_h(Y_v(nh)))$ with $a_h=\EE Z$ and $\psi_h(y)=\EE[|\cN(h)|\,\omega_g(2yD)]$, which is non-decreasing with $\psi_h(0+)=0$. Hence, using Step 1 and Lemma~\ref{lem:ext}(b) for the term with $\psi_h$,
    \begin{equation*}
        \limsup_{t\to\infty}\Big|e^{-\beta t}\sum_{u\in\cN(t)}g(z_u(t))-M_\infty(g)\Big|\le\|g\|_\infty\,a_h\,W\quad\text{almost surely.}
    \end{equation*}
    Since $Z\to0$ as $h\to0$ and $Z\le1+|\cN(1)|$ for $h\le1$, $a_h\to0$ by dominated convergence. Letting $h=1/k\to0$ proves the convergence. Intersecting the events over a countable dense subset of $C(\overline\HH)$ and dividing by $W_t\to W>0$ gives $\mu_t\to\mu_\infty$ weakly. Finally, the genealogy is independent of the motion and each $z_u(t)$ has the law of $z_t$, so $\EE\mu_t(g)=\EE g(z_t)$; bounded convergence gives $\EE\mu_\infty(g)=\EE g(X_\infty)=\pi_c(g)$.

    (iii) By (i), $\EE[M_\infty(f)M_\infty(g)]=\lim_t\EE[\cM_t(f)\cM_t(g)]$. Put $F(z)=\pi^{(c)}_z(f)$ and $G(z)=\pi^{(c)}_z(g)$; by the Markov property, $\EE_zF(z_r)=F(z)$ for all $r$, and similarly for $G$. The diagonal part of $\EE[\cM_t(f)\cM_t(g)]$ is at most $\|f\|_\infty\|g\|_\infty e^{-\beta t}$. For the off-diagonal part apply Lemma~\ref{lem:m2} to the functional $F(z^1(t))G(z^2(t))$: given the common path up to $\tau$, the two continuations are independent single particles started at $z_\tau$, so $\EE[F(z^1(t))G(z^2(t))]=\EE[F(z_\tau)G(z_\tau)]$, and
    \begin{equation*}
        \EE\sum_{u\neq v\in\cN(t)}F(z_u(t))G(z_v(t))=\int_0^t2\beta\,e^{\beta\tau}e^{2\beta(t-\tau)}\,\EE\big[F(z_\tau)G(z_\tau)\big]\,d\tau .
    \end{equation*}
    Multiplying by $e^{-2\beta t}$ and letting $t\to\infty$ gives (iii).
\end{proof}

\subsection{Fixed tilts}\label{sec:fixed}

\begin{prop}[Fixed tilt]\label{prop:fixed}
    Let $|\theta|<\sqrt{2\beta}$ with $\theta<c$, and let $s=c-\theta$. Almost surely:
    \begin{enumerate}[label=(\roman*)]
        \item $W_\theta(\infty)>0$ and $m_\theta$-almost every ray has velocity $\theta$, that is, speed $s$; the set $\Lambda_s$ is universally measurable, $\mu^s$ is a probability measure on $\bdr$ with $\mu^s(\Lambda_s)=1$, and in particular $\Lambda_s\neq\emptyset$;
        \item if $f(s)\le1$, then $\mu^s$ is exact dimensional with $\dim\mu^s=f(s)$, and $\mu^s\perp\Leb$;
        \item if $f(s)>1$, then $\mu^s\ll\Leb$, and $\mu^s$ is exact dimensional with $\dim\mu^s=1$;
        \item $\dimH\Lambda_s\ge f(s)\wedge1$.
    \end{enumerate}
\end{prop}

\begin{proof}
    (i) By Lemma~\ref{lem:ext}(c), $W_\theta(\infty)>0$, and by Lemma~\ref{lem:decomp}(i) and Lemma~\ref{lem:transfer}, $m_\theta$-almost every ray has velocity $\theta$. The set $R_s$ of rays of speed $s$ is a Borel subset of $\partial\cT$, and on it $\Phi$ is the pointwise limit of the locally constant maps $\xi\mapsto X_{\xi_n}(n)$ (Lemma~\ref{lem:reg}), hence Borel; so $\Lambda_s=\Phi(R_s)$ is analytic, hence universally measurable, and $\mu^s(\Lambda_s)=1$.

    (ii), (iii) Since $\mu^s=M^\theta/W_\theta(\infty)$ with $0<W_\theta(\infty)<\infty$, $\mu^s$ and $M^\theta$ have the same local dimensions and the same Lebesgue type. By Proposition~\ref{prop:key}(a), (b) and Lemma~\ref{lem:transfer}, almost surely, for $M^\theta$-almost every $x$,
    \begin{equation*}
        \min(f(s),1)\le\ldim_{M^\theta}(x)\le\udim_{M^\theta}(x)\le f(s) .
    \end{equation*}
    If $f(s)\le1$, this is exact dimensionality with dimension $f(s)$; then $\mu^s$ is singular by Lemma~\ref{lem:diff}(d) if $f(s)<1$, and by Proposition~\ref{prop:crit} if $f(s)=1$. If $f(s)>1$, Proposition~\ref{prop:key}(c) and Lemma~\ref{lem:transfer} give $\lD M^\theta<\infty$ $M^\theta$-almost everywhere, so $\mu^s\ll\Leb$ by Lemma~\ref{lem:diff}(b), and $\mu^s$ is exact dimensional of dimension $1$ by Lemma~\ref{lem:diff}(c).

    (iv) Lemma~\ref{lem:diff}(e), applied to a Borel subset of $\Lambda_s$ of full $\mu^s$-measure intersected with $\{\ldim_{\mu^s}\ge f(s)\wedge1\}$, gives $\dimH\Lambda_s\ge f(s)\wedge1$.
\end{proof}

Every $s>0$ with $f(s)>1$ satisfies $|s-c|<\sqrt{2\beta}$, since then $\beta-(s-c)^2/2>s>0$. The reverse inequality to (iv) is proved in Section~\ref{sec:speed}; (iii) is proved for fixed $\theta$ only.

\begin{proof}[Proof of Theorem~\ref{thm:measure}(1), (2)]
    Take $\theta=0$ in Proposition~\ref{prop:fixed}. Then $s=c$, $f(c)=\beta/c$ and $\mu^c=M_\infty/W=\mu_\infty$. By Proposition~\ref{prop:fixed}(ii), (iii), $\mu_\infty$ is exact dimensional with $\dim\mu_\infty=(\beta/c)\wedge1$; it is singular if $\beta\le c$ and absolutely continuous if $\beta>c$.
\end{proof}

\subsection{Square integrability: proof of Theorem \ref{thm:measure}(3)}\label{sec:L2}

Theorem~\ref{thm:measure}(3) is the last sentence of the following proposition, which also gives the expected squared $L^2$ norm of the unnormalised density. It is stated for the unnormalised limit measure $M_\infty=W\mu_\infty$, because the many-to-two formula computes moments of $M_\infty$, not of $\mu_\infty$; almost sure statements about densities transfer between the two since $0<W<\infty$. Integrals of densities are with respect to $\Leb$ on $\bdr$.

\begin{prop}[Square integrability]\label{prop:L2}
    Let $\beta>c$ and let $\rho$ be the density of $M_\infty$, so that $\rho/W$ is the density of $\mu_\infty$.
    \begin{enumerate}[label=(\roman*)]
        \item If $\beta>c+\frac12$, then
        \begin{equation*}
            \EE\int\rho(x)^2\,dx=\frac{2\beta\,\|q_c\|_2^2}{\beta-c-\frac12}<\infty,\qquad \|q_c\|_2^2=\frac{\Gamma(c+\frac12)^2\,\Gamma(2c+\frac12)}{\sqrt\pi\,\Gamma(c)^2\,\Gamma(2c+1)} .
        \end{equation*}
        For $c=\frac12$ this reads $\EE\int\rho^2=\beta/(\pi(\beta-1))$.
        \item If $c<\beta\le c+\frac12$, then $\int\rho(x)^2\,dx=\infty$ almost surely.
    \end{enumerate}
    In particular the density of $\mu_\infty$ is in $L^2$ almost surely if $\beta>c+\frac12$, and almost surely not in $L^2$ if $c<\beta\le c+\frac12$.
\end{prop}

Let $k_r=(2r)^{-1}\II_{[-r,r]}$, so that $(M_\infty*k_r)(x)=M_\infty(B(x,r))/2r$ up to the boundary of the balls, which carries no mass. For $z=(X,Y)\in\HH$ let $q_z(x)=q_c((x-X)/Y)/Y$ be the density of $\pi^{(c)}_z$. By Proposition~\ref{prop:constr}(iii) with $f=g=\II_{B(x,r)}$ and Tonelli,
\begin{equation}\label{eq:L2approx}
    \EE\int(M_\infty*k_r)^2\,dx=2\beta\int_0^\infty e^{-\beta\tau}\,\EE\Big[\int(q_{z_\tau}*k_r)^2\,dx\Big]\,d\tau .
\end{equation}
By Jensen's inequality $\int(q_z*k_r)^2\le\|q_z\|_2^2=\|q_c\|_2^2/Y$, with convergence as $r\to0$ since $q_c\in L^2$, and $\EE[1/Y_\tau]=\EE e^{-B_\tau+c\tau}=e^{(c+\frac12)\tau}$.

\emph{Proof of (i).} Let $\beta>c+\frac12$. By dominated convergence the right-hand side of \eqref{eq:L2approx} converges to $2\beta\|q_c\|_2^2/(\beta-c-\frac12)$ as $r\to0$, and it is bounded by this value. By Fatou's lemma $\liminf_{r\to0}\|M_\infty*k_r\|_2<\infty$ almost surely; along a (random) sequence $r_j\to0$ with bounded norms there is a weakly convergent subsequence in $L^2$, and since $M_\infty*k_r\to M_\infty$ weakly as measures, its limit is a density $\rho\in L^2$ of $M_\infty$ with $\|\rho\|_2\le\liminf_j\|M_\infty*k_{r_j}\|_2$. Hence $\EE\|\rho\|_2^2\le2\beta\|q_c\|_2^2/(\beta-c-\frac12)$. Conversely, $M_\infty*k_r=\rho*k_r$ and $\|\rho*k_r\|_2\le\|\rho\|_2$, so $\EE\|\rho\|_2^2\ge\EE\|M_\infty*k_r\|_2^2$ for every $r$, which gives equality. The value of $\|q_c\|_2^2$ is in Lemma~\ref{lem:harm}; for $c=\frac12$ it is $1/(2\pi)$, which gives $\beta/(\pi(\beta-1))$.

\emph{Proof of (ii).} Let $c<\beta\le c+\frac12$. The idea is that $\cE:=\int\rho^2$ satisfies the smoothing inequality $\cE\ge\sum_ua_u(t)\cE^{(u)}$, where $a_u(t)=e^{-2\beta t}/Y_u(t)$ is the $L^2$ cost of rescaling; if the $a_u(t)$ are large or numerous enough, the product of the Laplace transforms of the $a_u(t)\cE^{(u)}$ tends to $0$, and $\cE=\infty$. The density $\rho$ exists by Theorem~\ref{thm:measure}(2), and $\cE\in(0,\infty]$, where $\cE>0$ because $M_\infty\neq0$. By \eqref{eq:decomp:t}, $\rho(x)=\sum_{u\in\cN(t)}e^{-\beta t}Y_u(t)^{-1}\rho^{(u)}((x-X_u(t))/Y_u(t))$, and dropping the non-negative cross terms,
\begin{equation*}
    \cE\ge\sum_{u\in\cN(t)}a_u(t)\,\cE^{(u)},\qquad a_u(t)=\frac{e^{-2\beta t}}{Y_u(t)}=e^{-2\beta t+ct-\eta_u(t)},
\end{equation*}
where the $\cE^{(u)}$ are independent copies of $\cE$, independent of $\cF_t$. Let $\phi(a)=\EE e^{-a\cE}$. Then $\phi(a)<1$ for $a>0$, $\phi(a)\to\PP(\cE=0)=0$ as $a\to\infty$, and since $1-e^{-x}\ge(1-e^{-1})\min(x,1)$,
\begin{equation}\label{eq:laplace}
    1-\phi(a)\ge(1-e^{-1})\,a\,\EE\min(\cE,1/a).
\end{equation}
For every $\lambda>0$, $k>0$ and $t\ge0$, $\PP(\cE\le k)\le e^{\lambda k}\EE\prod_{u\in\cN(t)}\phi(\lambda a_u(t))$. It therefore suffices to show that almost surely $\prod_u\phi(\lambda a_u(t))\to0$ as $t\to\infty$ along some deterministic sequence: then dominated convergence gives $\PP(\cE\le k)=0$ for all $k$.

\emph{Case $\beta\le\frac12$.} Fix $\eps\in(0,\sqrt{2\beta})$ so small that $c-2\beta+\sqrt{2\beta}-2\eps>0$, which is possible because $c>0$ and $\sqrt{2\beta}\ge2\beta$. Proposition~\ref{prop:fixed}(i) with the single tilt $\theta=-\sqrt{2\beta}+\eps$ (which satisfies $|\theta|<\sqrt{2\beta}$ and $\theta<c$) gives almost surely a ray $\xi$ with $\eta_\xi(t)/t\to\theta$, so $\eta_\xi(t)\le-(\sqrt{2\beta}-2\eps)t$ for large $t$, and $\max_ua_u(t)\ge e^{(c-2\beta+\sqrt{2\beta}-2\eps)t}\to\infty$. Hence $\prod_u\phi(\lambda a_u(t))\le\phi(\lambda\max_ua_u(t))\to0$.

\emph{Case $\beta>\frac12$.} Here $\sum_ua_u(t)=e^{(c+\frac12-\beta)t}W_{-1}(t)$ and $W_{-1}(t)\to W_{-1}(\infty)\in(0,\infty)$ by Lemma~\ref{lem:ext}(c), since $1<\sqrt{2\beta}$. By Lemma~\ref{lem:ext}(a) and Lemma~\ref{lem:reg}, $\min_u\eta_u(t)\ge-(\sqrt{2\beta}+\eps)t$ for all large real $t$, so
\begin{equation*}
    \max_ua_u(t)\le e^{(c+\frac12-\beta)t}\,e^{(\sqrt{2\beta}-\beta-\frac12+\eps)t},\qquad\sqrt{2\beta}-\beta-\tfrac12=-\big(\sqrt\beta-\tfrac{1}{\sqrt2}\big)^2<0 .
\end{equation*}
If $\beta<c+\frac12$, then $S_t:=\sum_ua_u(t)\to\infty$. Put $\psi(a)=-\log\phi(\lambda a)$; by \eqref{eq:laplace}, $\psi(a)\ge1-\phi(\lambda a)\ge C_2^{-1}\min(a,1)$ for some $C_2<\infty$, and $\psi(a)\to\infty$ as $a\to\infty$. Deterministically, either $\max_ua_u\ge\sqrt{S_t}$, and then $\sum_u\psi(a_u)\ge\psi(\sqrt{S_t})$; or $\max_ua_u<\sqrt{S_t}$, and then for $S_t\ge1$, $\sum_u\min(a_u,1)\ge S_t/\sqrt{S_t}$, so $\sum_u\psi(a_u)\ge C_2^{-1}\sqrt{S_t}$. In both cases $-\log\prod_u\phi(\lambda a_u(t))\to\infty$. If $\beta=c+\frac12$, then $\sum_ua_u(t)\to W_{-1}(\infty)\in(0,\infty)$ and $\max_ua_u(t)\to0$, so by \eqref{eq:laplace}, with $h(b)=\EE\min(\cE,b)$ for deterministic $b>0$,
\begin{equation*}
    -\log\prod_u\phi(\lambda a_u(t))\ge(1-e^{-1})\,\lambda\sum_ua_u(t)\;h\Big(\frac{1}{\lambda\max_ua_u(t)}\Big)\to\infty,
\end{equation*}
because $h(b)\uparrow\EE\cE=\infty$ as $b\to\infty$: indeed $\EE\cE\ge\EE\|M_\infty*k_r\|_2^2$ for every $r$, and letting $r\to0$ in \eqref{eq:L2approx} with Fatou's lemma gives $\EE\cE\ge2\beta\|q_c\|_2^2\int_0^\infty e^{(c+\frac12-\beta)\tau}d\tau=\infty$. \qed

\section{The speed spectrum: coverings and boundary speeds}\label{sec:speed}

Covering $\Lambda_s$ by the particles at time $n$ whose $\eta$-velocity is close to $c-s$ (Lemma~\ref{lem:covering}) gives $\dimH\Lambda_s\le f(s)$ simultaneously for all $s>0$ with $|s-c|\le\sqrt{2\beta}$; Roberts' theorem and K\"onig's lemma give $\Lambda_s\neq\emptyset$ at each positive boundary speed.

\begin{lem}[Covering by velocity windows]\label{lem:covering}
    For a compact interval $J=[j_1,j_2]\subset(0,\infty)$ and $\eps\in(0,j_1/4)$ let
    \begin{equation*}
        \Theta_J=[c-j_2-\eps,\,c-j_1+\eps],\qquad b_J=\beta-\min_{\vartheta\in\Theta_J}\vartheta^2/2,\qquad G_n=\{u\in\cN(n):\eta_u(n)/n\in\Theta_J\},
    \end{equation*}
    and, for $T\in\NN$, let $A_T$ be the set of endpoints $\Phi(\xi)$ of the rays $\xi$ with $\eta_\xi(n)/n\in\Theta_J$ for all integers $n\ge T$. For each such $J$ and $\eps$ there is a constant $C_J=C_{J,\eps}<\infty$ such that, almost surely, for all rational $j_1<j_2$ and $\eps$ simultaneously:
    \begin{enumerate}[label=(\roman*)]
        \item $\bigcup_{s\in J}\Lambda_s\subset\bigcup_TA_T$;
        \item $|G_n|\le e^{(b_J+\eps)n}$ for all large $n$, and for all $T$ and all $n\ge\max(T,n_0)$, with $n_0$ as in Lemma~\ref{lem:reg}, the set $A_T$ is covered by the $|G_n|$ intervals of length $2C_Je^{-(j_1-2\eps)n}$ centred at the points $X_u(n)$, $u\in G_n$.
    \end{enumerate}
\end{lem}

\begin{proof}
    A ray $\xi$ with $\eta_\xi(n)/n\in\Theta_J$ for $n\ge T$ has $Y_\xi(n)\le e^{-(j_1-\eps)n}$, so its endpoint is defined by Lemma~\ref{lem:reg}. (i) Every ray of speed $s\in J$ satisfies $\eta_\xi(n)/n\to c-s\in[c-j_2,c-j_1]\subset\operatorname{int}\Theta_J$, hence $\eta_\xi(n)/n\in\Theta_J$ for large $n$. (ii) By \eqref{eq:many-to-one}, $\EE|G_n|=e^{\beta n}\PP(B_n/n\in\Theta_J)\le e^{b_Jn}$, so Markov's inequality and the Borel--Cantelli lemma give $|G_n|\le e^{(b_J+\eps)n}$ for all large $n$, almost surely for all rational $j_1,j_2,\eps$ at once. Let $n\ge\max(T,n_0)$ and $x=\Phi(\xi)\in A_T$. Then $u=\xi_n$ lies in $G_n$, and by Lemma~\ref{lem:reg}, using $Y_\xi(k)\le e^{-(j_1-\eps)k}$ for $k\ge n$,
    \begin{equation*}
        |x-X_u(n)|\le\sum_{k\ge n}k\,e^{\varrho_k}e^{-(j_1-\eps)k}\le C_Je^{-(j_1-2\eps)n}. \qedhere
    \end{equation*}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:speedspec}(1) and of the upper bound in (3)]
    Both hold simultaneously for all $s$. A ray of speed $s$ satisfies $\eta_\xi(n)/n\to c-s$, which is impossible if $|c-s|>\sqrt{2\beta}$ by Lemma~\ref{lem:ext}(a). This is (1). For the upper bound, Lemma~\ref{lem:covering}(ii) gives, for large $n$,
    \begin{equation*}
        \mathcal H^\gamma_\infty(A_T)\le e^{(b_J+\eps)n}\,(2C_J)^\gamma e^{-\gamma(j_1-2\eps)n},
    \end{equation*}
    and the covering intervals have length tending to $0$. If $\gamma(j_1-2\eps)>b_J+\eps$, the right-hand side tends to $0$, and $\mathcal H^\gamma(A_T)=0$. Thus, by Lemma~\ref{lem:covering}(i), almost surely, simultaneously for all rational $j_1<j_2$ and $\eps$,
    \begin{equation*}
        \dimH\bigcup_{s\in J}\Lambda_s\le\frac{(b_J+\eps)_+}{j_1-2\eps}
    \end{equation*}
    (if $b_J+\eps<0$, then $G_n$ is eventually empty and so is $A_T$). For a given $s$ with $|s-c|\le\sqrt{2\beta}$ let $J\downarrow\{s\}$ and $\eps\downarrow0$; continuity of $f$ gives $\dimH\Lambda_s\le f(s)$ for all such $s$ at once. The bound by $1$ is trivial. If $|s-c|=\sqrt{2\beta}$, then $f(s)=0$, so $\dimH\Lambda_s=0$.
\end{proof}

\emph{Boundary speeds: non-emptiness in (2).} We use a result of Roberts \cite[Theorem 1]{roberts_fine_2015} on BBM with binary branching at rate $1$ and standard Brownian motion started at $0$: with $A_*=3^{4/3}\pi^{2/3}2^{-7/6}$ and the fixed curve $g(t)=\sqrt2t-A_*t^{1/3}+A_*t^{1/3}/\log^2(t+e)-1$, with positive probability, for every $t\ge0$ some particle alive at time $t$ has stayed above $g$ on $[0,t]$.

\begin{prop}[Boundary speeds]\label{prop:bdry}
    Almost surely there are rays $\xi^+,\xi^-$ with $\eta_{\xi^\pm}(t)/t\to\pm\sqrt{2\beta}$. Consequently, almost surely $\Lambda_{c+\sqrt{2\beta}}\neq\emptyset$, and, if $\beta<c^2/2$, also $\Lambda_{c-\sqrt{2\beta}}\neq\emptyset$.
\end{prop}

\begin{proof}
    \emph{Scaling.} $(\sqrt\beta\,\eta_u(t/\beta))_u$ is a BBM as in \cite{roberts_fine_2015}, with the same genealogy. Since $1/\log^2\ge0$, Roberts' theorem gives $p:=\PP(E)>0$ for $E=\{\forall t\ \exists v\in\cN(t):\ \eta_v(r)>h(r)\ \forall r\le t\}$, where $h(r)=\sqrt{2\beta}\,r-A_*\beta^{-1/6}r^{1/3}-\beta^{-1/2}$.

    \emph{K\"onig's lemma.} On $E$ let $G'_n=\{u\in\cN(n):\eta_u>h\text{ on }[0,n]\}$. Each $G'_n$ is finite and non-empty, and the ancestor at time $k\le n$ of an element of $G'_n$ lies in $G'_k$. The graph on the vertices $(n,u)$, $u\in G'_n$, joining $(n+1,u)$ to $(n,\text{ancestor of }u\text{ at time }n)$, is an infinite, locally finite rooted tree, so it has an infinite path $u_0,u_1,\dots$ with $u_n\in G'_n$ an ancestor of $u_{n+1}$. The ray $\xi$ through all $u_n$ satisfies $\eta_\xi(r)>h(r)$ for all $r\ge0$.

    \emph{Zero--one law.} For $u\in\cN(n)$ let $E^{(u)}$ be the event $E$ for $\cT^{(u)}$; on $E^{(u)}$ the construction gives a ray through $u$ with $\eta_\xi(n+r)-\eta_u(n)>h(r)$ for all $r$, hence $\liminf_t\eta_\xi(t)/t\ge\sqrt{2\beta}$. The event $H^+=\bigcup_{n\ge0}\bigcup_{u\in\cN(n)}E^{(u)}$ is measurable ($E$ is the intersection over integer horizons, and paths are continuous), and by the branching property $\PP((H^+)^c)\le\EE(1-p)^{|\cN(n)|}\to0$ as $n\to\infty$. So $\PP(H^+)=1$.

    \emph{Velocity and endpoints.} By Lemmas~\ref{lem:ext}(a) and~\ref{lem:reg} (valid for all rays at once), $\limsup_t\eta_\xi(t)/t\le\sqrt{2\beta}$ for every ray; so on $H^+$ there is a ray $\xi^+$ with $\eta_{\xi^+}(t)/t\to\sqrt{2\beta}$. The $\eta$-tree is invariant in law under $\eta\mapsto-\eta$, which gives $\xi^-$. Now $-\log Y_{\xi^\pm}(t)/t\to c\mp\sqrt{2\beta}$, which is positive for the lower sign, and for the upper sign if and only if $\beta<c^2/2$. In these cases $\xi^\pm$ has speed $c\mp\sqrt{2\beta}$, and by Lemma~\ref{lem:reg} it has an endpoint $\Phi(\xi^\pm)\in\Lambda_{c\mp\sqrt{2\beta}}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:speedspec}(2), and of (3) for each fixed $s$]
    The speeds $s>0$ with $|s-c|=\sqrt{2\beta}$ are $c+\sqrt{2\beta}$ and, if $\beta<c^2/2$, $c-\sqrt{2\beta}$. For them Proposition~\ref{prop:bdry} gives $\Lambda_s\neq\emptyset$, and the upper bound gives $\dimH\Lambda_s=0$; this is (2). For a fixed $s$ with $|s-c|<\sqrt{2\beta}$, Proposition~\ref{prop:fixed}(i), (iv) with $\theta=c-s$ gives $\Lambda_s\neq\emptyset$ and $\dimH\Lambda_s\ge f(s)\wedge1$, and the upper bound gives equality. Hence (3) holds almost surely for each fixed $s$, and so simultaneously for all $s$ in any countable set.
\end{proof}

\section{Simultaneity in the speed: proof of Theorem \ref{thm:speedspec}(3) and Proposition \ref{prop:mus}}\label{sec:simult}

The proof of Proposition~\ref{prop:fixed} does not extend to all tilts at once, because it uses, for each $\theta$, a property of $\QQ_\theta$-almost every ray, that is, an event of probability one that depends on $\theta$. We replace it by three ingredients: (i) continuity of $\theta\mapsto m_\theta$, via the analytic dependence of $W_\theta$ on $\theta$ (Lemmas~\ref{lem:unif} and~\ref{lem:allparam}); (ii) a Borel--Cantelli argument for the measures $m_\theta$, uniform over small windows of $\theta$, showing that $m_\theta$-typical rays have velocity $\theta$ (Lemma~\ref{lem:vel}); (iii) a bound on the $m_\theta$-mass of the rays at which $M^\theta$ is too concentrated, obtained at a single time $N\approx n/s$ from a pair count in a tube (Lemma~\ref{lem:twopoint}). No other section uses the results of this section. We prove:

\begin{prop}[All speeds]\label{prop:mus}
    Let $c>0$ and $\beta>0$. Almost surely, simultaneously for all $s>0$ with $|s-c|<\sqrt{2\beta}$: $\dim_{\rm P}\Lambda_s=\dimH\Lambda_s=f(s)\wedge1$; $\mu^s$ is a probability measure on $\partial\HH$ carried by $\Lambda_s$; it is exact dimensional with $\dim\mu^s=f(s)\wedge1$; and it is singular with respect to Lebesgue measure if $f(s)\le1$.
\end{prop}

Together with Theorem~\ref{thm:speedspec}(1), (2), proved in Section~\ref{sec:speed}, the first assertion completes the proof of Theorem~\ref{thm:speedspec}. For $f(s)<1$ singularity follows from exact dimensionality; the set $\{s:f(s)=1\}$ has at most two points, and at each of them singularity is Proposition~\ref{prop:fixed}(ii) for that fixed $s$.

Throughout this section $\cI=(-\sqrt{2\beta},\sqrt{2\beta})$. For $\lambda\in\mathbb C$ let $W_\lambda(t)=\sum_{u\in\cN(t)}\exp(\lambda\eta_u(t)-(\beta+\lambda^2/2)t)$, and for $n\in\NN$ and $u\in\cN(n)$ let $w_u(\lambda)=\exp(\lambda\eta_u(n)-(\beta+\lambda^2/2)n)$; $W^{(u)}_\lambda$ is the same quantity computed from $\cT^{(u)}$. For fixed $\omega$ and $t$, $\lambda\mapsto W_\lambda(t)$ is entire. By linearity \eqref{eq:many-to-one} extends to complex $F$ with $\EE\sum_u|F|<\infty$; in particular $\EE W_\lambda(t)=e^{\beta t}\EE[e^{\lambda B_t}]e^{-(\beta+\lambda^2/2)t}=1$.

\begin{lem}[Uniform convergence]\label{lem:unif}
    Let $\Theta\subset\cI$ be a compact interval. Almost surely, $W_\theta(n)$ converges uniformly in $\theta\in\Theta$ as $n\to\infty$ through $\NN$; the limit is continuous in $\theta$, coincides for each fixed $\theta$ almost surely with $W_\theta(\infty)$ of Lemma~\ref{lem:ext}(c), and satisfies $W_\theta(\infty)>0$ for all $\theta\in\Theta$. Moreover there is ${p_*}>1$ with $\EE\big[\sup_{\theta\in\Theta}W_\theta(\infty)^{p_*}\big]<\infty$.
\end{lem}

\begin{proof}
    Let $\theta_*=\max_\Theta|\theta|$ and choose ${p_*}\in(1,2]$ with ${p_*}\theta_*^2<2\beta$. For $\lambda=\vartheta+i\varphi$ let $\psi(\lambda)=(1-{p_*})\beta+{p_*}({p_*}-1)\vartheta^2/2+{p_*}\varphi^2/2$. On $\Theta$, $\psi(\theta)=({p_*}-1)({p_*}\theta^2/2-\beta)<0$, so there are $r_0\in(0,1]$ and $\alpha_0>0$ with $\psi\le-\alpha_0$ on the closed $r_0$-neighbourhood $\mathcal D$ of $\Theta$ in $\mathbb C$, a stadium whose boundary $\Gamma$ has length $2|\Theta|+2\pi r_0$.

    Let $D_n(\lambda)=W_\lambda(n+1)-W_\lambda(n)=\sum_{u\in\cN(n)}w_u(\lambda)\big(W^{(u)}_\lambda(1)-1\big)$. Given $\cF_n$ the summands are independent and centred, so
    \begin{equation*}
        \EE\big[|D_n(\lambda)|^2\mid\cF_n\big]=\EE|W_\lambda(1)-1|^2\sum_{u\in\cN(n)}|w_u(\lambda)|^2\le C_2\sum_{u\in\cN(n)}|w_u(\lambda)|^2,\qquad C_2=\sup_{\lambda\in\mathcal D}\EE|W_\lambda(1)-1|^2,
    \end{equation*}
    and $C_2<\infty$ because $|W_\lambda(1)|\le e^{|\beta+\lambda^2/2|}\sum_{v\in\cN(1)}e^{\vartheta\eta_v(1)}$ and $\EE\big(\sum_ve^{\vartheta\eta_v(1)}\big)^2\le e^{2\vartheta^2}\EE|\cN(1)|^2$, as in the proof of Lemma~\ref{lem:ext}(c). By the conditional Jensen inequality and $(\sum_ux_u^2)^{1/2}\le(\sum_ux_u^{p_*})^{1/{p_*}}$ for $x_u\ge0$, ${p_*}\le2$,
    \begin{equation*}
        \EE|D_n(\lambda)|^{p_*}\le C_2^{{p_*}/2}\,\EE\sum_{u\in\cN(n)}|w_u(\lambda)|^{p_*}=C_2^{{p_*}/2}e^{n\psi(\lambda)}\le C_2^{{p_*}/2}e^{-\alpha_0n},\qquad \lambda\in\mathcal D,
    \end{equation*}
    where we used $|w_u(\lambda)|=\exp(\vartheta\eta_u(n)-(\beta+(\vartheta^2-\varphi^2)/2)n)$ and \eqref{eq:many-to-one}. By Cauchy's formula $|D_n(\theta)|\le(2\pi r_0)^{-1}\int_\Gamma|D_n(\lambda)|\,|d\lambda|$ for $\theta\in\Theta$, so by Minkowski's integral inequality
    \begin{equation*}
        \Big\|\sup_{\theta\in\Theta}|D_n(\theta)|\Big\|_{p_*}\le\frac{|\Gamma|}{2\pi r_0}\,\sup_{\lambda\in\Gamma}\|D_n(\lambda)\|_{p_*}\le Ce^{-\alpha_0n/{p_*}}
    \end{equation*}
    (by continuity the supremum may be taken over a countable dense subset of $\Theta$). Hence $\sum_n\sup_\Theta|D_n|\in L^{p_*}$. This gives almost sure uniform convergence on $\Theta$, continuity of the limit, and $\|\sup_\Theta W_\theta(\infty)\|_{p_*}\le1+\sum_n\|\sup_\Theta|D_n|\|_{p_*}<\infty$; for fixed $\theta$ the limit along integers is the limit of Lemma~\ref{lem:ext}(c).

    \emph{Positivity.} Write $Z_\theta=W_\theta(\infty)$, and $Z^{(u)}_\theta$ for the same limit computed from $\cT^{(u)}$, $u\in\cN(n)$. The identity $W_\theta(n+m)=\sum_{u\in\cN(n)}w_u(\theta)W^{(u)}_\theta(m)$ holds for all $\theta$ and $m$. Letting $m\to\infty$, uniformly on $\Theta$ by the first part applied to the finitely many $\cT^{(u)}$, we get, almost surely,
    \begin{equation}\label{eq:decompall}
        Z_\theta=\sum_{u\in\cN(n)}w_u(\theta)Z^{(u)}_\theta\qquad\text{for all }\theta\in\Theta .
    \end{equation}
    Given $\cF_n$, the continuous processes $(Z^{(u)}_\theta)_{\theta\in\Theta}$, $u\in\cN(n)$, are independent copies of $(Z_\theta)_{\theta\in\Theta}$. Let $g_\delta(\theta)=\PP(Z_\theta\le\delta)$. By continuity of $Z$ and the portmanteau theorem, $\limsup_{\theta'\to\theta}g_\delta(\theta')\le g_\delta(\theta)$, so $g_\delta$ is upper semicontinuous; and $g_\delta(\theta)\downarrow\PP(Z_\theta=0)=0$ as $\delta\downarrow0$ by Lemma~\ref{lem:ext}(c). The open sets $\{g_{1/j}<\frac14\}$ increase and cover $\Theta$, so there is $\delta>0$ with $g_\delta\le\frac14$ on $\Theta$. Let $\omega_Z(h)=\sup\{|Z_\theta-Z_{\theta'}|:\theta,\theta'\in\Theta,\ |\theta-\theta'|\le h\}$ and choose $h>0$ with $\PP(\omega_Z(h)\ge\delta)\le\frac14$. Cover $\Theta$ by intervals $\Theta_1,\dots,\Theta_m$ of length at most $h$ and pick $\theta_j\in\Theta_j$. If $Z$ vanishes somewhere in $\Theta_j$, then $Z_{\theta_j}\le\delta$ or $\omega_Z(h)\ge\delta$, so $P_j:=\PP(\exists\theta\in\Theta_j:Z_\theta=0)\le\frac12$. By \eqref{eq:decompall}, since all weights are positive and $Z^{(u)}\ge0$, if $Z$ vanishes somewhere in $\Theta_j$, then every $Z^{(u)}$, $u\in\cN(n)$, vanishes somewhere in $\Theta_j$. Hence
    \begin{equation*}
        \PP(\exists\theta\in\Theta:Z_\theta=0)\le\sum_{j=1}^m\EE\big[P_j^{|\cN(n)|}\big]\le m\,\EE\big[2^{-|\cN(n)|}\big]\longrightarrow0\qquad(n\to\infty). \qedhere
    \end{equation*}
\end{proof}

\begin{lem}[Branching measures for all tilts]\label{lem:allparam}
    Almost surely the following holds, with $m_\theta$ defined in the proof.
    \begin{enumerate}[label=(\roman*)]
        \item For every $\theta\in\cI$, $m_\theta$ is a finite measure on $\partial\cT$ of total mass $W_\theta(\infty)>0$, and for each fixed $\theta$ it coincides almost surely with the measure $m_\theta$ of Section~\ref{sec:measures}.
        \item Let $\Theta\subset\cI$ be a compact interval, and for $n\in\NN$ and $u\in\cN(n)$ let $\overline Z_u=\sup_{\theta\in\Theta}W^{(u)}_\theta(\infty)$. Then $m_\theta([u])\le w_u(\theta)\overline Z_u$ for $\theta\in\Theta$, and given $\cF_n$ the $\overline Z_u$, $u\in\cN(n)$, are independent copies of $\overline Z=\sup_{\theta\in\Theta}W_\theta(\infty)$.
    \end{enumerate}
\end{lem}

\begin{proof}
    Apply Lemma~\ref{lem:unif} to compact intervals exhausting $\cI$ and to the countably many processes $\cT^{(u)}$, $u\in\cN(n)$, $n\in\NN$; this is legitimate although $\cN(n)$ is random, because for each fixed Ulam--Harris label $u$ and $n\in\NN$ the branching property gives $\PP(u\in\cN(n)$ and Lemma~\ref{lem:unif} fails for $\cT^{(u)})=0$, and there are countably many pairs $(u,n)$. Then, almost surely, for all $n\in\NN$ and $u\in\cN(n)$ the limit $W^{(u)}_\theta(\infty)$ exists locally uniformly in $\theta\in\cI$ and is continuous and positive. Every cylinder $[v]$, $v\in\cN(t)$, is the disjoint union of the cylinders $[u]$, $u\in\cN(\lceil t\rceil)$, of the descendants of $v$. Set $m_\theta([u])=w_u(\theta)W^{(u)}_\theta(\infty)$ for $u\in\cN(n)$, $n\in\NN$, and extend additively. The consistency relation between $m_\theta([u])$ and the masses of the cylinders of the descendants of $u$ in $\cN(n+1)$ holds for all $\theta\in\cI$, by passing to the limit in the corresponding identity for finite sums, as in \eqref{eq:decompall}. Hence, on one event of probability one, $m_\theta$ is a finite measure on $\partial\cT$ of total mass $W_\theta(\infty)>0$ for every $\theta\in\cI$; for each fixed $\theta$ it coincides almost surely with the measure of Section~\ref{sec:measures}, since the cylinder masses at integer times agree. (Convergence of $W_\theta(t)$ in continuous time for all $\theta$ at once is neither claimed nor needed.) This proves (i), and (ii) follows from the definition and the branching property.
\end{proof}

\begin{lem}[Velocities]\label{lem:vel}
    Almost surely, for every $\theta\in\cI$, $m_\theta$-almost every ray $\xi$ has velocity $\theta$. Consequently, almost surely, for every $s>0$ with $|s-c|<\sqrt{2\beta}$, $m_{c-s}$-almost every ray has speed $s$, $\mu^s=\Phi_*m_{c-s}/W_{c-s}(\infty)$ is a probability measure with $\mu^s(\Lambda_s)=1$, and $\Lambda_s\neq\emptyset$.
\end{lem}

\begin{proof}
    Let $\Theta\subset\cI$ be a compact interval, let $\overline Z_u$ be as in Lemma~\ref{lem:allparam}(ii), and let $\eps\in(0,1]$. For $\theta\in\Theta$ and $u\in\cN(n)$ with $\eta_u(n)\ge(\theta+\eps)n$ we have $w_u(\theta)=w_u(\theta+\eps)\exp(-\eps\eta_u(n)+(\theta\eps+\eps^2/2)n)\le e^{-\eps^2n/2}w_u(\theta+\eps)$. Hence
    \begin{equation*}
        \sup_{\theta\in\Theta}m_\theta\big(\{\xi:\eta_\xi(n)\ge(\theta+\eps)n\}\big)\le e^{-\eps^2n/2}\sum_{u\in\cN(n)}\overline Z_u\sup_{\alpha\in\Theta+\eps}w_u(\alpha)=:R_n .
    \end{equation*}
    For a compact interval $\Theta'$, by \eqref{eq:many-to-one} and completing the square,
    \begin{equation*}
        \EE\sum_{u\in\cN(n)}\sup_{\alpha\in \Theta'}w_u(\alpha)=\int_\RR\sup_{\alpha\in \Theta'}\frac{e^{-(y-\alpha n)^2/2n}}{\sqrt{2\pi n}}\,dy=1+|\Theta'|\sqrt{n/2\pi},
    \end{equation*}
    so $\EE R_n\le e^{-\eps^2n/2}(1+|\Theta|\sqrt n)\,\EE\overline Z$ is summable, and $\sum_nR_n<\infty$ almost surely. By the Borel--Cantelli lemma for the finite measures $m_\theta$, for every $\theta\in\Theta$, $m_\theta$-almost every ray satisfies $\eta_\xi(n)<(\theta+\eps)n$ for all large $n$. Lower deviations are treated in the same way, with $\theta-\eps$ and $\Theta-\eps$. Taking $\eps=1/j$ and compact intervals exhausting $\cI$ gives $\eta_\xi(n)/n\to\theta$ along integers, for all $\theta\in\cI$ and $m_\theta$-almost every $\xi$; Lemma~\ref{lem:reg} bounds $\sup_{t\in[n,n+1]}|\eta_\xi(t)-\eta_\xi(n)|$ by $\varrho_n=o(n)$ for all rays. The remaining claims follow as in the proof of Proposition~\ref{prop:fixed}(i): for $\theta<c$ the rays of velocity $\theta$ have speed $c-\theta$ and form a Borel set $R_{c-\theta}$ on which $\Phi$ is defined, so $\Lambda_{c-\theta}=\Phi(R_{c-\theta})$ is analytic and $\mu^{c-\theta}(\Lambda_{c-\theta})=1$.
\end{proof}

\begin{lem}[Pair count in a tube]\label{lem:twopoint}
    Let $\theta_0\in\cI$ with $\theta_0<c$, let $s_0=c-\theta_0$ and $\kappa_0=\beta-\theta_0^2/2$, let $\eps'>0$ with $|\theta_0|\eps'<\kappa_0$, and let $N_0\in\NN$. For integers $N\ge N_0$ let
    \begin{equation*}
        \cA_N=\{u\in\cN(N):\ |\eta_u(k)-\theta_0k|\le\eps'k\ \text{for all integers }k\in[N_0,N]\}.
    \end{equation*}
    There is $C<\infty$, depending on $\theta_0,\eps',N_0,\beta,c$ but not on $N$ or $r$, such that for all integers $N\ge N_0$ and all $r\in(0,1]$
    \begin{equation*}
        \EE\sum_{u,v\in\cN(N),\,u\neq v}w_u(\theta_0)w_v(\theta_0)\,\II\{u\in \cA_N\}\,\II\{|X_u(N)-X_v(N)|\le r\}\le C(1+N)\,r^{a'},
    \end{equation*}
    where $a'=\min\big((\kappa_0-|\theta_0|\eps')/(s_0+\eps'),1\big)$.
\end{lem}

\begin{proof}
    The idea: a pair $(u,v)$ that branched at time $\tau$ costs $e^{-\kappa_0\tau}$, and the probability that their horizontal positions at time $N$ are $r$-close is about $\min(1,r/Y(\tau))$; this is the two-point analogue of the key estimate. Apply Lemma~\ref{lem:m2} to the weights and indicators in the claim, keeping the tube condition only up to time $\tau$. Let $\eta$ be the common $\eta$-path on $[0,\tau]$, $\eta^i$ the $\eta$-coordinate of $z^i$, $Y(\tau)=e^{\eta(\tau)-c\tau}$, and $t_*=\min(1,N-\tau)$. Then
    \begin{equation*}
        e^{\beta\tau}e^{2\beta(N-\tau)}w(z^1)w(z^2)=e^{-\beta\tau}e^{2\theta_0\eta(\tau)-\theta_0^2\tau}M^1M^2,\qquad M^i=\exp\big(\theta_0(\eta^i(N)-\eta(\tau))-\theta_0^2(N-\tau)/2\big).
    \end{equation*}

    \emph{Step 1: horizontal anti-concentration.} Given the $\eta$-paths, $X^1(N)-X^2(N)=\int_\tau^NY^1dH^1-\int_\tau^NY^2dH^2$ is centred Gaussian with variance at least $\int_\tau^{\tau+t_*}(Y^1)^2\ge t_*Y(\tau)^2e^{-2c-2S}$, where $S=\sup_{t\le t_*}|\eta^1(\tau+t)-\eta(\tau)|$. Hence
    \begin{equation*}
        \PP\big(|X^1(N)-X^2(N)|\le r\mid\eta^1,\eta^2\big)\le\min\big(1,\,r\,t_*^{-1/2}e^{c+S}e^{c\tau-\eta(\tau)}\big).
    \end{equation*}

    \emph{Step 2: the parts after the branching.} We use $\min(1,xy)\le\min(1,x)\max(1,y)$; the pair $(M^1,S)$ and $M^2$ are independent of the path up to $\tau$, $\EE M^2=1$, and by Girsanov's theorem $\EE[M^1e^{c+S}]=e^c\,\EE e^{\sup_{t\le t_*}|B_t+\theta_0t|}\le e^{c+|\theta_0|}\EE e^{\sup_{t\le1}|B_t|}=:C_1$. So the integrand in \eqref{eq:m2} is at most
    \begin{equation*}
        g(\tau)=2\beta C_1e^{-\beta\tau}\,\EE\Big[e^{2\theta_0\eta(\tau)-\theta_0^2\tau}\,\II_{A_\tau}\min\big(1,rt_*^{-1/2}e^{c\tau-\eta(\tau)}\big)\Big],
    \end{equation*}
    where $A_\tau=\{|\eta(k)-\theta_0k|\le\eps'k$ for all integers $k\in[N_0,\tau]\}$.

    \emph{Step 3: the tube constraint.} Let $\tau\ge N_0$, $k=\lfloor\tau\rfloor$ and $Q=\eta(\tau)-\eta(k)$, which is independent of $\eta|_{[0,k]}$. On $A_\tau$ we have $e^{2\theta_0\eta(k)-\theta_0^2k}\le e^{\theta_0\eta(k)-\theta_0^2k/2}e^{(\theta_0^2/2+|\theta_0|\eps')k}$ and $e^{ck-\eta(k)}\le e^{(s_0+\eps')k}$. Since $\EE e^{\theta_0\eta(k)-\theta_0^2k/2}=1$,
    \begin{equation*}
        \EE\big[\cdots\big]\le e^{(\theta_0^2/2+|\theta_0|\eps')k}\,\EE\Big[e^{2\theta_0Q-\theta_0^2(\tau-k)}\max(1,e^{c-Q})\Big]\min\big(1,rt_*^{-1/2}e^{(s_0+\eps')k}\big),
    \end{equation*}
    and the middle factor is at most $C_3=e^c\sup_{t\le1}\EE e^{(2|\theta_0|+1)|B_t|}$. With $e^{-\beta\tau}\le e^{-\beta k}$ this gives $g(\tau)\le Ce^{-(\kappa_0-|\theta_0|\eps')k}\min(1,rt_*^{-1/2}e^{(s_0+\eps')k})$. For $\tau<N_0$ we drop $A_\tau$ and bound the minimum by its second argument: $g(\tau)\le2\beta C_1rt_*^{-1/2}e^{c\tau}\EE e^{(2\theta_0-1)\eta(\tau)-\theta_0^2\tau}\le C_{N_0}rt_*^{-1/2}$.

    \emph{Step 4: summation.} Now $t_*=1$ for $\tau\le N-1$, and $\int_{N-1}^N\min(1,b(N-\tau)^{-1/2})\,d\tau\le2\min(1,b)$ for $b>0$. Finally, for $k\ge0$, $r\le1$, $b'>0$ and $s'>0$ one has $e^{-b'k}\min(1,re^{s'k})\le r^{\min(b'/s',1)}$ (consider $re^{s'k}\le1$ and $re^{s'k}>1$ separately). Summing over $k\le N$ gives the claim.
\end{proof}

\begin{lem}[Upper local dimension from coverings]\label{lem:cover}
    Let $A\subset\bdr$, $b\in\RR$ and $\chi,C>0$, and suppose that for all large $n\in\NN$ the set $A$ is covered by at most $e^{bn}$ sets of diameter at most $Ce^{-\chi n}$. Then for every finite Borel measure $\nu$ on $\bdr$ and every $q>b/\chi$, the set $\{x\in A:\udim_\nu(x)>q\}$ has outer $\nu$-measure $0$.
\end{lem}

\begin{proof}
    Let $r_n=Ce^{-\chi n}$ and $E_n=\{x\in A:\nu(B(x,2r_n))<r_n^q\}$. If $b<0$ then $A=\emptyset$; let $b\ge0$. A covering set $U$ that contains a point $x\in E_n$ lies in $B(x,2r_n)$, so its outer measure is less than $r_n^q$. Hence the outer measure of $E_n$ is at most $e^{bn}r_n^q=C^qe^{(b-\chi q)n}$, which is summable, and $\limsup_nE_n$ is $\nu$-null. For $x\in A\setminus\limsup_nE_n$ and large $n$, $\nu(B(x,2r_n))\ge r_n^q$; for $r\in[2r_{n+1},2r_n]$ this gives $\nu(B(x,r))\ge r_{n+1}^q\ge(e^{-\chi}r/2)^q$, so $\udim_\nu(x)\le q$.
\end{proof}

\begin{lem}[Upper bounds for all speeds]\label{lem:upper}
    Almost surely, for every $s>0$ with $|s-c|<\sqrt{2\beta}$: $\udim_{\mu^s}(x)\le f(s)\wedge1$ for $\mu^s$-almost every $x$, and $\dim_{\rm P}\Lambda_s\le f(s)\wedge1$.
\end{lem}

\begin{proof}
    Use Lemma~\ref{lem:covering} for rational $j_1<j_2$ and $\eps$: almost surely, for all of them at once, for $n$ large and $n\ge\max(T,n_0)$, the set $A_T$ is covered by at most $e^{(b_J+\eps)n}$ intervals of length $2C_Je^{-(j_1-2\eps)n}$. By Lemma~\ref{lem:cover}, for every finite Borel measure $\nu$ the set of $x\in A_T$ with $\udim_\nu(x)>(b_J+\eps)/(j_1-2\eps)$ is $\nu$-null, for every $T$. Now let $s\in(j_1,j_2)$ and $\nu=\mu^s$; since $\mu^s(\Lambda_s)=1$ (Lemma~\ref{lem:vel}) and $\Lambda_s\subset\bigcup_TA_T$, we get $\udim_{\mu^s}\le(b_J+\eps)/(j_1-2\eps)$ $\mu^s$-almost everywhere, and letting $[j_1,j_2]\downarrow\{s\}$ and $\eps\downarrow0$ gives $\udim_{\mu^s}\le f(s)$, by continuity of $f$. Lemma~\ref{lem:cover} with $A=[-R,R]$, covered for large $n$ by at most $e^{(1+\eps)n}$ intervals of length $e^{-n}$, gives $\udim_\nu\le1$ $\nu$-almost everywhere for every finite $\nu$.

    \emph{Packing dimension.} The same coverings show that each $A_T$ is bounded and has upper box dimension at most $(b_J+\eps)_+/(j_1-2\eps)$ (the covering numbers may be computed along the geometrically decreasing scales $C_Je^{-(j_1-2\eps)n}$). Since $\dim_{\rm P}F\le\overline{\dim}_{\rm B}F$ for every $F$ and packing dimension is countably stable, equivalently $\dim_{\rm P}F=\inf\{\sup_i\overline{\dim}_{\rm B}F_i:F\subset\bigcup_iF_i\}$ \cite[Section 3.4, Lemma 3.7 and Proposition 3.8]{falconer_fractal_2003}, and $\Lambda_s\subset\bigcup_TA_T$ for $s\in(j_1,j_2)$, we get $\dim_{\rm P}\Lambda_s\le(b_J+\eps)_+/(j_1-2\eps)$; letting $[j_1,j_2]\downarrow\{s\}$ and $\eps\downarrow0$, and using $\dim_{\rm P}\Lambda_s\le1$, almost surely $\dim_{\rm P}\Lambda_s\le f(s)\wedge1$ for all $s>0$ with $|s-c|<\sqrt{2\beta}$ simultaneously.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:mus}]
    By Lemma~\ref{lem:vel}, almost surely $\mu^s$ is a probability measure with $\mu^s(\Lambda_s)=1$ and $\Lambda_s\neq\emptyset$ for all $s>0$ with $|s-c|<\sqrt{2\beta}$. Write $M^\theta=\Phi_*m_\theta=W_\theta(\infty)\mu^{c-\theta}$. We show:
    \begin{equation}\label{eq:star}
        \text{almost surely, for every }\theta\in\cI\text{ with }\theta<c:\quad\ldim_{M^\theta}(x)\ge f(c-\theta)\wedge1\ \text{ for }M^\theta\text{-almost every }x.
    \end{equation}
    Given \eqref{eq:star} and Lemma~\ref{lem:upper}, $\mu^s$ is exact dimensional with $\dim\mu^s=f(s)\wedge1$ for all $s$ at once (local dimensions of $\mu^{c-\theta}$ and $M^\theta$ agree), Lemma~\ref{lem:diff}(d) gives singularity if $f(s)<1$, and Lemma~\ref{lem:diff}(e), applied to a Borel subset of the analytic set $\Lambda_s$ of full $\mu^s$-measure, intersected with $\{\ldim_{\mu^s}\ge f(s)\wedge1\}$, gives $\dimH\Lambda_s\ge f(s)\wedge1$; Lemma~\ref{lem:upper} gives $\dim_{\rm P}\Lambda_s\le f(s)\wedge1$, and $\dimH\le\dim_{\rm P}$. It remains to prove \eqref{eq:star}.

    \emph{Reduction to windows.} It suffices to prove: for every $\theta_0\in\cI$ with $\theta_0<c$ and every $\delta\in(0,a_0)$, where $a_0:=f(c-\theta_0)\wedge1>0$, there is a window $\Theta_0=[\theta_0-\varsigma,\theta_0+\varsigma]\subset\cI\cap(-\infty,c)$, on which $|f(c-\theta)\wedge1-a_0|\le\delta$, such that almost surely
    \begin{equation}\label{eq:window}
        \text{for every }\theta\in\Theta_0:\quad\ldim_{M^\theta}(x)\ge a_0-\delta\ \text{ for }M^\theta\text{-almost every }x.
    \end{equation}
    Indeed, let $L\subset\cI\cap(-\infty,c)$ be a compact interval and $j$ an integer with $1/j<\min_L(f(c-\cdot)\wedge1)$. The interiors of the windows for $\theta_0\in L$ and $\delta=1/j$ cover $L$, so a finite subcover can be chosen deterministically, before any event of probability one is intersected; for $\theta$ in such a window the bound reads $a_0-1/j\ge f(c-\theta)\wedge1-2/j$. Intersecting the finitely many events, then over $j$ and over a compact exhaustion of $\cI\cap(-\infty,c)$, gives \eqref{eq:star}.

    \emph{Parameters.} Fix $\theta_0$ and $\delta$, let $s_0=c-\theta_0>0$ and $\kappa_0=\beta-\theta_0^2/2>0$, so $a_0=\min(\kappa_0/s_0,1)$. The parameters below have the following roles: $\delta$ is the loss in the exponent; $\Theta$ is a fixed compact interval around $\theta_0$, and ${p_*}>1$ is the moment exponent of Lemma~\ref{lem:unif} on it; $\eps'$ is the half-width of the tube, chosen so that the exponent $a'$ of Lemma~\ref{lem:twopoint} loses at most $\delta/4$; $\lambda_0=|\theta_0|\eps'+\eps'^2/2$ bounds the change of the log-weights when $\theta$ moves within $\eps'$ of $\theta_0$; and $\varsigma<\eps'$ is the half-width of the window. They are chosen in the order $\delta\to\Theta,{p_*}\to\eps'\to\varsigma\to N_0\to n$. Precisely, let $\Theta\subset\cI$ be a compact interval containing $\theta_0$ in its interior, let ${p_*}\in(1,2]$ be as in Lemma~\ref{lem:unif} for $\Theta$, and $\overline Z=\sup_\Theta W_\theta(\infty)\in L^{p_*}$. Choose $\eps'\in(0,s_0/4)$ so small that
    \begin{equation}\label{eq:const}
        \lambda_0<\kappa_0,\qquad a'\ge a_0-\delta/4,\qquad 4\lambda_0/s_0<({p_*}-1)\delta/2,
    \end{equation}
    and then $\varsigma\in(0,\eps')$ so small that $\Theta_0\subset\Theta\cap(-\infty,c)$ and $|f(c-\theta)\wedge1-a_0|\le\delta$ on $\Theta_0$.

    \emph{Truncation.} For $N_0\in\NN$ let $G_{N_0}$ be the closed set of rays with $|\eta_\xi(k)-\theta_0k|\le\eps'k$ for all integers $k\ge N_0$. On $G_{N_0}$, $Y_\xi(k)\le e^{-(s_0-\eps')k}$ for $k\ge N_0$, so $\Phi$ is defined there (Lemma~\ref{lem:reg}). For $\theta\in\Theta_0$ let $M^\theta_{N_0}=\Phi_*(m_\theta|_{G_{N_0}})\le M^\theta$. We show below that for every $N_0$, almost surely,
    \begin{equation}\label{eq:trunc}
        \text{for every }\theta\in\Theta_0:\quad\ldim_{M^\theta_{N_0}}(x)\ge a_0-\delta\ \text{ for }M^\theta_{N_0}\text{-almost every }x .
    \end{equation}
    This implies \eqref{eq:window}. Indeed, fix $\theta\in\Theta_0$. By Lemma~\ref{lem:diff}(f) with $\nu_1=M^\theta_{N_0}\le\nu_2=M^\theta$, the set $E=\{x:\ldim_{M^\theta}(x)<a_0-\delta\}$, which is Borel because $x\mapsto M^\theta(B(x,r))$ is lower semicontinuous and, by monotonicity in $r$, the $\liminf$ may be taken along $r=e^{-k}$, is $M^\theta_{N_0}$-null for every $N_0$. By Lemma~\ref{lem:vel}, $m_\theta$-almost every ray has velocity $\theta$, and $|\theta-\theta_0|<\eps'$, so $m_\theta(\partial\cT\setminus\bigcup_{N_0}G_{N_0})=0$ and $M^\theta(E)=\lim_{N_0}M^\theta_{N_0}(E)=0$.

    \emph{Bad rays.} Fix $N_0$, write $G=G_{N_0}$, let $n_0$ be as in Lemma~\ref{lem:reg}, and let $N_2$ be such that $\sum_{k\ge N}k\,e^{\varrho_k-(s_0-\eps')k}$ is at most $e^{-(s_0-2\eps')N}$ for all $N\ge N_2$. For $n\in\NN$ let $r_n=e^{-n}$, $x_n=r_n^{a_0-\delta}$ and $N=N(n)=\lceil n/(s_0-2\eps')\rceil$, so that $n/s_0\le N\le 2n/s_0+1$; let $\cA_N$ be as in Lemma~\ref{lem:twopoint}. The quantities $S_n$ below are defined for all $n\ge2$ with $N\ge\max(N_0,N_2)$, a deterministic condition; the pathwise estimates that follow also use $N\ge n_0(\omega)$, which holds for all $n$ beyond a random index, and finitely many omitted $n$ do not affect the Borel--Cantelli argument. For such $n$ and $\xi\in G$ we have $\xi_N\in \cA_N$ and, by Lemma~\ref{lem:reg}, $|\Phi(\xi)-X_{\xi_N}(N)|\le r_n$. So if $\xi,\xi'\in G$ and $|\Phi(\xi)-\Phi(\xi')|<r_n$, then $|X_{\xi_N}(N)-X_{\xi'_N}(N)|\le3r_n$, and for $\theta\in\Theta_0$, $\xi\in G$ and $u=\xi_N$,
    \begin{equation*}
        M^\theta_{N_0}\big(B(\Phi(\xi),r_n)\big)\le Q_u(\theta):=\sum_{v\in \cA_N}m_\theta([v])\,\II\{|X_u(N)-X_v(N)|\le3r_n\}.
    \end{equation*}
    Let $B_n(\theta)=\{\xi\in G:M^\theta_{N_0}(B(\Phi(\xi),r_n))>x_n\}$, a Borel set: on $G$, $\Phi$ is the uniform limit of the locally constant maps $\xi\mapsto X_{\xi_N}(N)$ (by the tail bound of Lemma~\ref{lem:reg}), hence continuous, and $x\mapsto M^\theta_{N_0}(B(x,r_n))$ is lower semicontinuous. Then $B_n(\theta)\subset\bigcup\{[u]:u\in \cA_N,\ Q_u(\theta)>x_n\}$, and separating the term $v=u$ in $Q_u$,
    \begin{equation}\label{eq:bad}
        m_\theta(B_n(\theta))\le\sum_{u\in \cA_N}m_\theta([u])\,\II\{m_\theta([u])>x_n/2\}+\frac2{x_n}\sum_{u\neq v\in \cA_N}m_\theta([u])\,m_\theta([v])\,\II\{|X_u(N)-X_v(N)|\le3r_n\}.
    \end{equation}
    For $u\in \cA_N$ and $\theta\in\RR$, $\log(w_u(\theta)/w_u(\theta_0))=(\theta-\theta_0)(\eta_u(N)-\theta_0N)-(\theta-\theta_0)^2N/2\le\eps'^2N/2$, and $w_u(\theta_0)\le e^{-(\kappa_0-|\theta_0|\eps')N}$ since $\theta_0\eta_u(N)\le\theta_0^2N+|\theta_0|\eps'N$. Hence $w_u(\theta)\le e^{\lambda_0N}w_u(\theta_0)$ and $w_u(\theta)\le e^{-(\kappa_0-\lambda_0)N}$. With $m_\theta([u])\le w_u(\theta)\overline Z_u$ (Lemma~\ref{lem:allparam}(ii)), the right-hand side of \eqref{eq:bad} is at most, simultaneously for all $\theta\in\Theta_0$,
    \begin{align*}
        S_n={}&e^{\lambda_0N}\sum_{u\in\cN(N)}w_u(\theta_0)\overline Z_u\II\{\overline Z_u>y_n\}+\frac{2e^{2\lambda_0N}}{x_n}\sum_{u\neq v\in\cN(N)}\\&\qquad\qquad w_u(\theta_0)w_v(\theta_0)\II\{u\in \cA_N\}\II\{|X_u(N)-X_v(N)|\le3r_n\}\overline Z_u\overline Z_v,
    \end{align*}
    with $y_n=\frac12x_ne^{(\kappa_0-\lambda_0)N}$; in the second sum we used $v\in \cA_N$ for the comparison of weights and then dropped this condition. Given $\cF_N$, the $\overline Z_u$ are independent copies of $\overline Z$, independent of $\cF_N$. Since $\EE\sum_uw_u(\theta_0)=1$, $\EE[\overline Z;\overline Z>y]\le y^{1-{p_*}}\EE\overline Z^{p_*}$, and $y_n\ge\frac12r_n^{a_0-\delta-\kappa_0/s_0}e^{-\lambda_0N}\ge\frac12r_n^{-\delta}e^{-\lambda_0N}$ (as $N\ge n/s_0$ and $a_0\le\kappa_0/s_0$), the first part of $S_n$ has expectation at most $2\,\EE\overline Z^{p_*} e^{2\lambda_0N}r_n^{({p_*}-1)\delta}\le Ce^{(4\lambda_0/s_0-({p_*}-1)\delta)n}$. By Lemma~\ref{lem:twopoint} with $r=3r_n$ ($n\ge2$), the second part has expectation at most $2x_n^{-1}e^{2\lambda_0N}(\EE\overline Z)^2C(1+N)(3r_n)^{a'}\le C(1+n)e^{(4\lambda_0/s_0-3\delta/4)n}$, using $a'\ge a_0-\delta/4$. By \eqref{eq:const} both bounds are summable, so $\sum_nS_n<\infty$ almost surely, and hence almost surely $\sum_nm_\theta(B_n(\theta))<\infty$ for every $\theta\in\Theta_0$. By the Borel--Cantelli lemma for the measure $m_\theta|_G$, for $m_\theta$-almost every $\xi\in G$ we have $M^\theta_{N_0}(B(\Phi(\xi),r_n))\le r_n^{a_0-\delta}$ for all large $n$, hence $M^\theta_{N_0}(B(\Phi(\xi),r))\le(er)^{a_0-\delta}$ for all small $r$. This is \eqref{eq:trunc}.
\end{proof}

\section{The limit set: proofs of Theorem \ref{thm:measure}(4), Theorem \ref{thm:limitset} and Corollary \ref{cor:newphase}}\label{sec:limitset}

Lower bounds on $\Lambda$ come from the fixed-speed measures $\mu^s$ of Section~\ref{sec:fixed} and upper bounds from coverings by descendants (Lemma~\ref{lem:coverL}). Each regime has one proposition: $\beta<c^2/2$ (Proposition~\ref{prop:transient}, with Propositions~\ref{prop:lebpos} and~\ref{prop:tangency}), $\beta=c^2/2$ (Proposition~\ref{prop:critcase}) and $\beta>c^2/2$ (Proposition~\ref{prop:rec}); Section~\ref{sec:assembly} assembles them.

\subsection{Accumulation points and coverings}\label{sec:acc}

For $z=(x,y)\in\HH$ let $\phi_z(z')=x+yz'$; it extends to a homeomorphism of $\overline\HH$ that maps $\partial\HH$ onto itself and fixes $\infty$, and $\phi_{z_u(t)}$ extends $S_u$. For $u\in\cN(t)$ let $\Lambda^{(u)}$ be the limit set of $\cT^{(u)}$, and let
\begin{equation*}
    X^*=\sup_{t\ge0,\,u\in\cN(t)}|X_u(t)|\in[0,\infty],
\end{equation*}
with $X^{*(u)}$ the same quantity computed from $\cT^{(u)}$.

\begin{lem}[Accumulation points]\label{lem:acc}
    \begin{enumerate}[label=(\roman*)]
        \item Almost surely: $\Lambda$ is closed; a point of $\partial\HH$ lies in $\Lambda$ if and only if it is the limit of $z_{u_i}(t_i)$ for some $u_i\in\cN(t_i)$ with $t_i\to\infty$; $\Lambda=\bigcup_{u\in\cN(t)}\phi_{z_u(t)}(\Lambda^{(u)})$ for every $t\ge0$; and $\Lambda\supset\Lambda_s$ for every $s>0$.
        \item If $\sup_{t,u}Y_u(t)<\infty$ and $\max_{u\in\cN(t)}Y_u(t)\to0$, then the process is transient. If moreover $X^*<\infty$, then $\Lambda\subset[-X^*,X^*]$ is a compact subset of $\bdr$.
    \end{enumerate}
\end{lem}

\begin{proof}
    (i) The set of accumulation points of a subset of the compact metric space $\overline\HH$ is closed, and so is $\partial\HH$; hence $\Lambda$ is closed. For $T>0$, finitely many particles are alive during $[0,T]$, with continuous paths in $\HH$, so the positions at times $t\le T$ form a compact subset of $\HH$. Hence a sequence of positions converging to a point of $\partial\HH$ has $t_i\to\infty$; conversely, a limit in $\partial\HH$ of points of $\HH$ is an accumulation point. Given $t$ and such a sequence, infinitely many $u_i$ descend from one $u\in\cN(t)$, since $\cN(t)$ is finite; by the branching property the positions of the descendants of $u$ at time $t+r$ are the images under $\phi_{z_u(t)}$ of the positions in $\cT^{(u)}$ at time $r$, and $t_i-t\to\infty$. This gives $\Lambda\subset\bigcup_u\phi_{z_u(t)}(\Lambda^{(u)})$, and the reverse inclusion follows in the same way. Finally, an endpoint $\Phi(\xi)=\lim_tz_\xi(t)$ (Lemma~\ref{lem:reg}) is an accumulation point.

    (ii) A compact subset of $\HH$ has $\inf Y>0$, so it contains no particle after some time. If $X^*<\infty$, all positions lie in the bounded set $[-X^*,X^*]\times(0,\sup Y]$, so their accumulation points in $\partial\HH$ lie in $[-X^*,X^*]$; with (i), $\Lambda$ is a compact subset of $\bdr$.
\end{proof}

\begin{lem}[Covering by descendants]\label{lem:coverL}
    Let $\mathcal C$ be a finite set of pairs $(u,n)$ with $n\in\NN$ and $u\in\cN(n)$, and suppose that for some $t_0$ every particle alive at a time $t\ge t_0$ is equal to or descends from some $u$ with $(u,n)\in\mathcal C$, $n\le t$. Then
    \begin{equation}\label{eq:coverL}
        \Lambda\setminus\{\infty\}\subset\bigcup_{(u,n)\in\mathcal C}\big[X_u(n)-Y_u(n)X^{*(u)},\,X_u(n)+Y_u(n)X^{*(u)}\big],
    \end{equation}
    where an interval with $X^{*(u)}=\infty$ is all of $\bdr$.
\end{lem}

\begin{proof}
    Let $x\in\Lambda\setminus\{\infty\}$. By Lemma~\ref{lem:acc}(i), $x=\lim_iz_{u_i}(t_i)$ with $t_i\to\infty$. Since $\mathcal C$ is finite, infinitely many $u_i$ descend from one $u$ with $(u,n)\in\mathcal C$. For these, by the branching property, $X_{u_i}(t_i)=X_u(n)+Y_u(n)x_i'$ with $|x_i'|\le X^{*(u)}$, and letting $i\to\infty$ gives the claim.
\end{proof}

\subsection{The transient regime \texorpdfstring{$\beta<c^2/2$}{beta < c*c/2}}\label{sec:transient}

For $L>0$ and a path with log-height $\ell$, let $\sigma_L=\inf\{t\ge0:\ell(t)\le-L\}$ be the first time its height is at most $e^{-L}$; for a single particle, $\ell_t=B_t-ct$.

\begin{lem}[First passage]\label{lem:fp}
    For a single particle and $0\le\beta\le c^2/2$, $\EE e^{\beta\sigma_L}=e^{(c-\sqrt{c^2-2\beta})L}=e^{dL}$.
\end{lem}

\begin{proof}
    $\sigma_L$ has the inverse Gaussian density $\frac{L}{\sqrt{2\pi t^3}}\exp(-(L-ct)^2/2t)$, so
    \begin{equation*}
        \EE e^{\beta\sigma_L}=e^{cL}\int_0^\infty\frac{L}{\sqrt{2\pi t^3}}e^{-L^2/2t-(c^2/2-\beta)t}\,dt=e^{cL}e^{-L\sqrt{c^2-2\beta}}
    \end{equation*}
    by the standard integral $\int_0^\infty\frac{L}{\sqrt{2\pi t^3}}e^{-L^2/2t-\lambda t}dt=e^{-L\sqrt{2\lambda}}$, $\lambda\ge0$.
\end{proof}

We decompose the process at the first time an ancestral path reaches height $e^{-L}$, rounded up to an integer. Rounding up makes the decomposition a consequence of the branching property at fixed times. Let
\begin{equation*}
    \cL_L=\{(u,n):\ n\in\NN,\ u\in\cN(n),\ \sigma_L(u)\in(n-1,n]\},
\end{equation*}
where $\sigma_L(u)$ is computed along the ancestral path of $u$. Every ray $\xi$ along which $Y_\xi\to0$ passes through exactly one element of $\cL_L$, namely $(\xi_{\lceil\sigma\rceil},\lceil\sigma\rceil)$ with $\sigma=\sigma_L$ computed along $\xi$.

\begin{lem}[Many-to-one at lattice stopping lines]\label{lem:mto}
    Let $F\ge0$ be a measurable function of a path $(z(r))_{r\le n}$, of $n\in\NN$, and of a process $\cT$. Then
    \begin{equation*}
        \EE\sum_{(u,n)\in\cL_L}F\big((z_u(r))_{r\le n},n,\cT^{(u)}\big)=\EE\Big[e^{\beta\lceil\sigma\rceil}\,\overline F\big((z(r))_{r\le\lceil\sigma\rceil},\lceil\sigma\rceil\big)\Big],\qquad \overline F(\cdot,n)=\int F(\cdot,n,\cT)\,\PP(d\cT),
    \end{equation*}
    where $z$ is a single particle and $\sigma=\sigma_L$ is computed along $z$.
\end{lem}

\begin{proof}
    The event $\{(u,n)\in\cL_L\}$ is $\cF_n$-measurable. Sum over $n$, condition on $\cF_n$, use the branching property at time $n$, and apply \eqref{eq:many-to-one} at time $n$ to the function $\II\{\sigma\in(n-1,n]\}\overline F(\cdot,n)$.
\end{proof}

\begin{prop}[Transient regime]\label{prop:transient}
    Let $\beta<c^2/2$.
    \begin{enumerate}[label=(\roman*)]
        \item Almost surely $\sup_{t,u}Y_u(t)<\infty$, $\max_{u\in\cN(t)}Y_u(t)\to0$ and $X^*<\infty$; and $\EE (X^*)^p<\infty$ for every $p\in(d,c+\sqrt{c^2-2\beta})$.
        \item Almost surely the process is transient, and $\Lambda\subset[-X^*,X^*]$ is a compact subset of $\bdr$.
        \item Almost surely $\dimH\Lambda=\min(1,d)$.
    \end{enumerate}
\end{prop}

\begin{proof}
    (i) Since $\sqrt{2\beta}<c$, Lemma~\ref{lem:ext}(a) and Lemma~\ref{lem:reg} give $\max_{u\in\cN(t)}(\eta_u(t)-ct)\to-\infty$, which proves the claims about $Y$. Fix $0<\delta<c-\sqrt{2\beta}$; then $\max_{u\in\cN(n)}Y_u(n)\le e^{-\delta n}$ for large $n$. Let $\Delta_n=\max_{v\in\cN(n+1)}\delta_{v,n}$ (Section~\ref{sec:reg}), so that $X^*\le\sum_n\Delta_n$; by Lemma~\ref{lem:reg}, $\Delta_n\le ne^{\varrho_n-\delta n}$ for large $n$, so $X^*<\infty$. For every $p>0$, since $\Delta_n^p\le\sum_{v\in\cN(n+1)}\delta_{v,n}^p$, \eqref{eq:many-to-one} and \eqref{eq:incr} for a single particle give $\EE\Delta_n^p\le e^{\beta(n+1)}\EE\delta_n^p\le C_pe^{\beta(n+1)}\EE e^{pm_n}$, and $\EE e^{pm_n}=\EE\sup_{[n,n+1]}Y^p\le Ce^{(p^2/2-pc)n}$. Hence $\EE\Delta_n^p\le C_pe^{(\beta+p^2/2-pc)n}$, and $\beta+p^2/2-pc<0$ if and only if $d<p<c+\sqrt{c^2-2\beta}$. For $p\le1$, $\EE (X^*)^p\le\sum_n\EE\Delta_n^p<\infty$; for $p>1$, Minkowski's inequality gives $\|X^*\|_p\le\sum_n\|\Delta_n\|_p<\infty$.

    (ii) This follows from (i) and Lemma~\ref{lem:acc}(ii).

    (iii) \emph{Upper bound.} We may assume $d<1$. Let $\gamma\in(d,c+\sqrt{c^2-2\beta})\cap(0,1]$, $r\in(0,1)$ and $L=\log(1/r)$. By (i), after some finite time $T$ all particles are below height $r$, so every particle alive at a time $t\ge T+1$ descends from an element $(u,n)$ of $\cL_L$ with $n\le T+1$, and $\cL_L$ is finite. By Lemma~\ref{lem:coverL} with $\mathcal C=\cL_L$, $\Lambda\setminus\{\infty\}$ is covered by the intervals of length $2Y_u(n)X^{*(u)}$, $(u,n)\in\cL_L$. Let $\sigma=\sigma_L$ be computed for a single particle and write $Y_{\lceil\sigma\rceil}=r\,e^{\Delta}$; by the strong Markov property at $\sigma$, $|\Delta|\le c+\sup_{t'\le1}|B'_{t'}|$ for a Brownian motion $B'$ independent of $\cF_\sigma$. By Lemma~\ref{lem:mto} and Lemma~\ref{lem:fp},
    \begin{equation*}
        \begin{aligned}
        \EE\sum_{(u,n)\in\cL_L}\big(2Y_u(n)X^{*(u)}\big)^\gamma&=2^\gamma\,\EE (X^*)^\gamma\,\EE\big[e^{\beta\lceil\sigma\rceil}r^\gamma e^{\gamma\Delta}\big]\\
        &\le Cr^\gamma\EE e^{\beta\sigma_L}=Cr^{\gamma-d}\to0
        \end{aligned}
    \end{equation*}
    as $r\to0$, where $\EE(X^*)^\gamma<\infty$ by (i). By Fatou's lemma, along a sequence $r_j\to0$ the sum on the left tends to $0$ almost surely; in particular all lengths tend to $0$, so $\mathcal H^\gamma(\Lambda\setminus\{\infty\})=0$. Hence $\dimH\Lambda\le d$, and $\dimH\Lambda\le1$ trivially.

    \emph{Lower bound.} Let $s^*=\sqrt{c^2-2\beta}$. Then $f(s^*)=d$ and $|s^*-c|=c-s^*=d=2\beta/(c+\sqrt{c^2-2\beta})<\sqrt{2\beta}$ because $\sqrt{2\beta}<c$. By Lemma~\ref{lem:acc}(i) and Proposition~\ref{prop:fixed}(iv) for the single speed $s^*$, $\dimH\Lambda\ge\dimH\Lambda_{s^*}\ge\min(1,d)$.
\end{proof}

\begin{prop}[Positive Lebesgue measure]\label{prop:lebpos}
    If $f(s)>1$ for some $s>0$, then $\Leb(\Lambda)>0$ almost surely.
\end{prop}

\begin{proof}
    Such an $s$ satisfies $|s-c|<\sqrt{2\beta}$, since $\beta-(s-c)^2/2>s>0$. By Proposition~\ref{prop:fixed}(i), (iii), $\mu^s$ is a non-zero absolutely continuous measure carried by $\Lambda_s$, and $\Lambda_s\subset\Lambda$ by Lemma~\ref{lem:acc}(i). Hence $\Leb(\Lambda)>0$.
\end{proof}

\begin{prop}[Tangency]\label{prop:tangency}
    Let $c>1$ and $\beta=c-\frac12$. Then $\Leb(\Lambda)=0$ almost surely.
\end{prop}

\begin{proof}
    Here $\beta<c^2/2$, $d=1$ and $c+\sqrt{c^2-2\beta}=2c-1>1$; choose $p\in(1,2c-1)$. By Proposition~\ref{prop:transient}(i) and Jensen's inequality, $\EE X^*\le(\EE (X^*)^p)^{1/p}<\infty$. Since $\Lambda\subset[-X^*,X^*]$ (Proposition~\ref{prop:transient}(ii)), $m:=\EE\Leb(\Lambda)<\infty$. Let $T$ be the first branching time. As in the proof of Lemma~\ref{lem:acc}(i), applied at time $T$, $\Lambda=S(\Lambda'\cup\Lambda'')$ with $S(x)=X_T+Y_Tx$, where $\Lambda',\Lambda''$ are the limit sets of the two subtrees in rescaled coordinates, independent of each other and of $(X_T,Y_T)$, and distributed as $\Lambda$. Hence $\Leb(\Lambda)=Y_T\big(\Leb(\Lambda')+\Leb(\Lambda'')-\Leb(\Lambda'\cap\Lambda'')\big)$. Since $T\sim\mathrm{Exp}(\beta)$ is independent of the motion, $\EE Y_T=\EE e^{(\frac12-c)T}=\beta/(\beta+c-\frac12)=\frac12$, and by Tonelli $\EE\Leb(\Lambda'\cap\Lambda'')=\int_{\bdr}\PP(x\in\Lambda)^2\,dx$ ($\Lambda$ is a random closed set). Therefore
    \begin{equation*}
        m=\tfrac12\Big(2m-\int_{\bdr}\PP(x\in\Lambda)^2\,dx\Big),
    \end{equation*}
    so $\PP(x\in\Lambda)=0$ for almost every $x$, and $m=0$.
\end{proof}

\subsection{The critical case \texorpdfstring{$\beta=c^2/2$}{beta = c*c/2}}\label{sec:critical}

Throughout this subsection $\beta=c^2/2$; along a single particle, $\ell_t=B_t-ct$ is a Brownian motion with drift $-c$. When $\beta<c^2/2$, the computation in the proof of Proposition~\ref{prop:transient}(i) gives $\sum_n\EE\Delta_n^p<\infty$ for $p\in(d,c+\sqrt{c^2-2\beta})$; at $\beta=c^2/2$ the exponent $\beta+p^2/2-pc=(p-c)^2/2$ is non-negative for every $p$, and we need a barrier instead.

\begin{prop}[Critical case]\label{prop:critcase}
    Let $\beta=c^2/2$. Almost surely:
    \begin{enumerate}[label=(\roman*)]
        \item $\sup_{t,u}Y_u(t)<\infty$ and $\max_{u\in\cN(t)}Y_u(t)\to0$; the process is transient; and $\Lambda$ is a non-empty closed subset of $\partial\HH$;
        \item $\dimH\Lambda=\min(1,c)$;
        \item $X^*<\infty$, and $\Lambda\subset[-X^*,X^*]$ is a compact subset of $\bdr$.
    \end{enumerate}
\end{prop}

\begin{lem}[Critical martingale]\label{lem:Wc}
    Let $\beta=c^2/2$ and $W_c(t)=\sum_{u\in\cN(t)}e^{c\eta_u(t)-(\beta+c^2/2)t}=\sum_{u\in\cN(t)}e^{c\ell_u(t)}$. Then $W_c(t)\to0$ almost surely, and $\PP(\sup_{t,u}\ell_u(t)>A)\le e^{-cA}$ for $A>0$.
\end{lem}

\begin{proof}
    $W_c$ is a non-negative martingale by \eqref{eq:many-to-one}, so it converges almost surely, and it suffices to identify the limit along integer times. In the setting of the proof of Lemma~\ref{lem:ext}(c), now with $\alpha=c$, we have $m(\alpha)=e^{\beta+c^2/2}$ and $\alpha m'(\alpha)/m(\alpha)=c^2=\log m(\alpha)$. So condition (iv) of Biggins' theorem as stated in \cite{lyons_simple_1997} fails, and by the equivalence of (ii) and (iv) there, $W_c(\infty)=0$ almost surely. For the second claim, $e^{c\ell_u(t)}\le W_c(t)$, and Doob's maximal inequality for $W_c$, with $W_c(0)=1$, gives $\PP(\sup_tW_c(t)\ge e^{cA})\le e^{-cA}$.
\end{proof}

For $A>0$ let $E_A=\{\sup_{t,u}\ell_u(t)\le A\}$; by Lemma~\ref{lem:Wc}, $\PP(E_A)\ge1-e^{-cA}$, and on $E_A$ every ancestral path satisfies $\ell\le A$.

\emph{Girsanov at the critical tilt.} For a single particle and $F\ge0$ measurable with respect to $(B_r)_{r\le t}$,
\begin{equation}\label{eq:gir}
    e^{\beta t}\,\EE[F]=\EE'\big[e^{-c\ell_t}F\big],
\end{equation}
where under $\PP'$, which has density $e^{cB_t-c^2t/2}=e^{c\ell_t+\beta t}$ on $\sigma(B_r:r\le t)$, the process $\ell$ is a standard Brownian motion. For $A>0$ let $\sigma_A=\inf\{t:\ell_t>A\}$. The transition density of $\ell$ under $\PP'$ killed at $\sigma_A$ is $p^A_t(x,y)=\varphi_t(y-x)-\varphi_t(2A-x-y)\le\varphi_t(y-x)\,2(A-x)(A-y)/t$ for $x,y<A$, where $\varphi_t$ is the centred Gaussian density with variance $t$. Hence, for $\lambda>0$,
\begin{equation}\label{eq:heat}
    \EE'_x\big[e^{\lambda\ell_t};\,t<\sigma_A\big]\le\frac{2(A-x)e^{\lambda A}}{\sqrt{2\pi}\,\lambda^2}\,t^{-3/2}.
\end{equation}

Recall the block increments $\delta_{v,n}$ and maxima $m_{v,n}$ of Section~\ref{sec:reg}, with \eqref{eq:incr} and \eqref{eq:chain}.

\begin{lem}[Summed increments]\label{lem:sum}
    Let $\beta=c^2/2$, $p>0$ and $\alpha\in\RR$ with $\varpi:=(1-\alpha)p>c$. Then $\Sigma_\alpha:=\sum_{k\ge0}\sum_{v\in\cN(k+1)}e^{-\alpha p\,m_{v,k}}\delta_{v,k}^p<\infty$ almost surely.
\end{lem}

\begin{proof}
    Let $A>0$ and $\lambda=\varpi-c$. By \eqref{eq:incr}, \eqref{eq:many-to-one} at time $k+1$ and \eqref{eq:gir}, with $m_k=\sup_{[k,k+1]}\ell$ for a single particle,
    \begin{equation*}
        \EE\sum_{v\in\cN(k+1)}\II\{\ell_v\le A\text{ on }[0,k+1]\}\,e^{-\alpha pm_{v,k}}\delta_{v,k}^p\le C_p\,\EE'\big[e^{-c\ell_{k+1}+\varpi m_k};\,k<\sigma_A\big]\le C_pC'\,\EE'\big[e^{\lambda\ell_k};\,k<\sigma_A\big],
    \end{equation*}
    with $C'=\EE'[e^{-c\ell_1+\varpi\sup_{[0,1]}\ell}]<\infty$, by writing the exponent as $\lambda\ell_k-c(\ell_{k+1}-\ell_k)+\varpi(m_k-\ell_k)$ and using the Markov property at time $k$. By \eqref{eq:heat} with $x=0$, $\EE[\Sigma_\alpha;E_A]\le C_pC'\big(1+\sum_{k\ge1}2Ae^{\lambda A}\lambda^{-2}k^{-3/2}\big)<\infty$. Hence $\Sigma_\alpha<\infty$ almost surely on $E_A$; let $A\to\infty$.
\end{proof}

The next lemma says that, uniformly over ancestral paths, an ancestral path visits heights above $e^{-h}$ in only $O(h^3)$ unit time blocks. The idea: after each visit to $[-h,A]$, the killed Brownian motion exceeds $A$ within time $(A+h)^2$ with a fixed probability $\rho_0$, so $J$ visits cost $(1-\rho_0)^J$, which beats the many-to-one weight $e^{ch}$ once $J\asymp h$; each visit accounts for $O(h^2)$ blocks. For a path $\ell$ on $[0,n]$ and $h\ge0$ let $V_h(n)$ be the number of $k\in\{0,\dots,n-1\}$ with $\sup_{[k,k+1]}\ell\ge-h$, and for $v\in\cN(n)$ let $V_h(v)$ be this number for the ancestral path of $v$.

\begin{lem}[Occupation of the top]\label{lem:occ}
    Let $\beta=c^2/2$ and $A>0$. Almost surely on $E_A$ there is $C(\omega)<\infty$ with $V_h(v)\le C(\omega)(1+h)^3$ for all real $h\ge0$, $n\in\NN$ and $v\in\cN(n)$.
\end{lem}

\begin{proof}
    Fix an integer $h\ge0$, put $b_h=(A+h)^2$, and for a path with $\ell_0=0$ let $T_1=0$ and $T_{j+1}=\inf\{t\ge T_j+b_h:\ell_t\ge-h\}$; these are stopping times, and $\ell_{T_j}\ge-h$ if $T_j<\infty$. Every $t\le n$ with $\ell_t\ge-h$ lies in $\bigcup_{j:T_j\le n}[T_j,T_j+b_h]$, and an interval of length $b_h$ meets at most $b_h+2$ unit blocks; so $V_h(n)\le(b_h+2)\#\{j:T_j\le n\}$. Let $J=J_h\ge2$ be an integer chosen below and $N_h=J_h(b_h+2)$; if $V_h(n)\ge N_h$, then $T_J\le n$.

    Under $\PP'$, $\ell$ is a standard Brownian motion. Let $D_j=\{T_j<\infty,\ T_j\le\sigma_A\}$. On $D_j$ we have $\ell_{T_j}\in[-h,A]$, and $D_{j+1}\subset D_j\cap\{\sup_{[T_j,T_j+b_h]}\ell\le A\}$. By the strong Markov property at $T_j$ and monotonicity in the starting point, $\PP'(D_{j+1}\mid\cF_{T_j})\le\PP'_{-h}(\sup_{[0,b_h]}\ell\le A)=1-2\bar\Phi(1)=:1-\rho_0$ on $D_j$, where $\bar\Phi$ is the standard normal tail. Hence $\PP'(D_J)\le(1-\rho_0)^{J-1}$.

    Let $Z_h$ be the number of pairs $(u,n)$, $n\ge1$, $u\in\cN(n)$, such that along the ancestral path of $u$ the event $D_J$ occurs with $T_J\in(n-1,n]$. This event is measurable with respect to the path on $[0,n]$, so by \eqref{eq:many-to-one} and \eqref{eq:gir}, $\EE Z_h=\EE'[e^{-c\ell_{\lceil T_J\rceil}};D_J]$ (note $T_J\ge b_h>0$). By the strong Markov property at $T_J$, $\ell_{T_J}-\ell_{\lceil T_J\rceil}$ is at most a variable distributed as $\sup_{[0,1]}B$, which has the law of $|B_1|$, and independent of $\cF_{T_J}$, so $\EE Z_h\le e^{ch}\,\EE e^{c|B_1|}\,\PP'(D_J)\le2e^{c^2/2}e^{ch}(1-\rho_0)^{J-1}$.

    Let $G_h$ be the event that some $v\in\cN(n)$, $n\in\NN$, has $V_h(v)\ge N_h$ and ancestral path $\le A$ on $[0,n]$. On $G_h$, $T_J\le n$ along $v$, and with $n'=\lceil T_J\rceil\le n$ and $u$ the ancestor of $v$ in $\cN(n')$, the pair $(u,n')$ is counted by $Z_h$. So $\PP(G_h)\le\EE Z_h$. With $J_h=2+\lceil(ch+2\log(1+h))/\log(1/(1-\rho_0))\rceil$ we get $\PP(G_h)\le2e^{c^2/2}(1+h)^{-2}$, which is summable over integers $h$, and $N_h\le C(A,c)(1+h)^3$. By the Borel--Cantelli lemma, almost surely on $E_A$ there is $h_0$ with $V_h(v)\le N_h$ for all integers $h\ge h_0$ and all $v$. Since $V_h$ is non-decreasing in $h$, for real $h\ge0$ we get $V_h(v)\le V_{h'}(v)\le N_{h'}$ with the integer $h'=\max(\lceil h\rceil,h_0)$, and $N_{h'}\le C(A,c)(1+h')^3\le C(A,c)(2+h_0)^3(1+h)^3$; this is the claim with $C(\omega)=C(A,c)(2+h_0)^3$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:critcase}]
    (i) By Lemma~\ref{lem:Wc}, $\max_ue^{c\ell_u(t)}\le W_c(t)\to0$, so $\max_{u\in\cN(t)}Y_u(t)\to0$ and $\sup_{t,u}Y_u(t)<\infty$. By Lemma~\ref{lem:acc}, the process is transient and $\Lambda$ is closed; it is non-empty since it contains $\Lambda_c\neq\emptyset$ (Proposition~\ref{prop:fixed}(i) with $\theta=0$).

    (ii) \emph{Lower bound.} $\Lambda\supset\Lambda_s$ for every $s$ (Lemma~\ref{lem:acc}(i)). Here $f(s)=c-s/2$, and the speeds $s\in(0,2c)$ satisfy $|s-c|<\sqrt{2\beta}=c$; so $\sup_{s>0}f(s)=c$ is approached along a sequence $s_k\downarrow0$, and Proposition~\ref{prop:fixed}(iv), applied to these countably many speeds, gives $\dimH\Lambda\ge\min(1,c)$.

    \emph{Upper bound.} It suffices to consider $c<1$; fix $\gamma\in(c,1]$. By Lemma~\ref{lem:sum} with $p=\gamma$ and $\alpha=0$, the tails $t_n:=\sum_{k\ge n}\sum_{v\in\cN(k+1)}\delta_{v,k}^\gamma$ tend to $0$ almost surely. Fix $n$ and apply Lemma~\ref{lem:coverL} with $\mathcal C=\{(u,n):u\in\cN(n)\}$ and $t_0=n$: with $R_u=Y_u(n)X^{*(u)}=\sup\{|X_w(t)-X_u(n)|:\ w\text{ a descendant of }u\text{ alive at }t\ge n\}$ and $J_u=[X_u(n)-R_u,X_u(n)+R_u]$, we get $\Lambda\setminus\{\infty\}\subset\bigcup_{u\in\cN(n)}J_u$. By \eqref{eq:chain} with $m=n$ and $(\sum_kx_k)^\gamma\le\sum_kx_k^\gamma$,
    \begin{equation*}
        R_u^\gamma\le\sum_{k\ge n}\ \sum_{v\in\cN(k+1),\ v\text{ descends from }u}\delta_{v,k}^\gamma,\qquad\text{so}\qquad\sum_{u\in\cN(n)}R_u^\gamma\le t_n,
    \end{equation*}
    because the index sets on the right are disjoint for distinct $u$. Hence $\max_u|J_u|\le2t_n^{1/\gamma}\to0$ and $\sum_u|J_u|^\gamma\le2^\gamma t_n\to0$, so $\mathcal H^\gamma(\Lambda\setminus\{\infty\})=0$. Letting $\gamma\downarrow c$ gives $\dimH\Lambda\le c$.

    (iii) Let $\alpha=\frac12$ and $p=2c+2$, so that $\varpi=(1-\alpha)p=c+1>c$, and let $q=p/(p-1)$ and $r=\alpha q>0$; any $\alpha\in(0,1)$ and $p>1$ with $(1-\alpha)p>c$ would do. H\"older's inequality splits $|X_w(t)|$ into $\Sigma_\alpha$, controlled by Lemma~\ref{lem:sum}, and the weights $\sum_ke^{rm_k}$, controlled by Lemma~\ref{lem:occ}, because ancestral paths spend only $O(h^3)$ unit blocks above $-h$. Fix $A>0$ and work on the almost sure subset of $E_A$ on which Lemmas~\ref{lem:sum} and~\ref{lem:occ} hold. Let $w$ be alive at time $t\in[n,n+1]$, let $v_k$ be as in \eqref{eq:chain} with $m=0$, and write $m_k=m_{v_k,k}\le A$. By \eqref{eq:chain} and H\"older's inequality,
    \begin{equation*}
        |X_w(t)|\le\sum_{k=0}^ne^{\alpha m_k}\cdot e^{-\alpha m_k}\delta_{v_k,k}\le\Big(\sum_{k=0}^ne^{rm_k}\Big)^{1/q}\,\Sigma_\alpha^{1/p}.
    \end{equation*}
    The blocks $k\le n$ with $m_k\ge0$ number at most $V_0(v)$ and contribute at most $e^{rA}$ each; for an integer $h\ge1$, those with $m_k\in[-h,-h+1)$ number at most $V_h(v)$ and contribute at most $e^{-r(h-1)}$ each. By Lemma~\ref{lem:occ}, $\sum_{k\le n}e^{rm_k}\le C(\omega)\big(e^{rA}+\sum_{h\ge1}(1+h)^3e^{-r(h-1)}\big)<\infty$, uniformly in $n$, $w$ and $t$. Hence $X^*<\infty$ almost surely on $E_A$, and, letting $A\to\infty$, almost surely. By Lemma~\ref{lem:acc}(ii), $\Lambda\subset[-X^*,X^*]$ is a compact subset of $\bdr$.
\end{proof}

\subsection{The regime \texorpdfstring{$\beta>c^2/2$}{beta > c*c/2}}\label{sec:recurrent}

\begin{prop}[The regime $\beta>c^2/2$]\label{prop:rec}
    If $\beta>c^2/2$, then $\Lambda=\partial\HH$ almost surely.
\end{prop}

For $z\in\HH$ let $\PP_z$ be the law of the process started from one particle at $z$, the image of $\PP$ under $\phi_z$. Throughout this subsection $\beta>c^2/2$; fix $a>0$ with
\begin{equation*}
    \gamma_a:=\beta-\tfrac{c^2}{2}-\lambda_1>0,\qquad\lambda_1:=\frac{\pi^2}{8a^2},
\end{equation*}
the principal Dirichlet eigenvalue of $-\frac12\frac{d^2}{dh^2}$ on $(-a,a)$, and for $R>0$ let $D=\{(x,y):|x|\le R,\ |\log y|\le a\}$ and $D'=\{(x,y):|x|\le R/2,\ |\log y|\le a/2\}$.

\begin{lem}[Strip estimates]\label{lem:strip}
    There are $C_a<\infty$ and $T_0$ such that for a Brownian motion $\ell$ with drift $-c$ started at $h_0$:
    \begin{enumerate}[label=(\alph*)]
        \item $\PP_{h_0}(|\ell|\le a\text{ on }[0,t])\le C_ae^{-(c^2/2+\lambda_1)t}$ for all $t\ge0$ and $|h_0|\le a$;
        \item $\PP_{h_0}(|\ell|\le a\text{ on }[0,T],\ |\ell_T|\le a/2)\ge\frac14e^{-ca}e^{-(c^2/2+\lambda_1)T}$ for $T\ge T_0$ and $|h_0|\le a/2$.
    \end{enumerate}
\end{lem}

\begin{proof}
    By Girsanov's theorem the probabilities equal $\EE_{h_0}[e^{-c(B_t-h_0)-c^2t/2};F]$ for the corresponding events $F$ of a driftless Brownian motion $B$, and on these events $-c(B_t-h_0)\le2ca$, resp.\ $\ge-ca$. The Dirichlet heat kernel of $(-a,a)$ is $p_t(x,y)=\frac1a\sum_{k\ge1}e^{-k^2\lambda_1t}\sin\frac{k\pi(x+a)}{2a}\sin\frac{k\pi(y+a)}{2a}$. For (a), $\int p_t(x,y)\,dy\le2\sum_ke^{-k^2\lambda_1t}\le C_ae^{-\lambda_1t}$ for $t\ge1$, and $\le1\le e^{\lambda_1}e^{-\lambda_1t}$ for $t<1$. For (b), for $|x|,|y|\le a/2$ the first term is at least $\frac1{2a}e^{-\lambda_1T}$ and the absolute value of the sum of the others is at most $\frac1ae^{-\lambda_1T}\sum_{m\ge3}e^{-m\lambda_1T}\le\frac1{4a}e^{-\lambda_1T}$ for $T\ge T_0$; integrate over $|y|\le a/2$.
\end{proof}

\begin{lem}[Good descendants]\label{lem:good}
    For $z\in D'$ let $N_z$ be the number of $v\in\cN(T)$ whose path stays in $D$ on $[0,T]$ and ends in $D'$, under $\PP_z$. There are $C_1<\infty$ and $q_0>0$, depending only on $a,c,\beta$, such that for all $T\ge T_0$, all $R\ge R(T):=e^a\sqrt{8T\log16}$ and all $z\in D'$: $\EE_zN_z\ge C_1^{-1}e^{\gamma_aT}$ and $\PP_z(N_z\ge\frac12C_1^{-1}e^{\gamma_aT})\ge q_0$.
\end{lem}

\begin{proof}
    \emph{First moment.} $\EE_zN_z=e^{\beta T}\PP_z(\text{path in }D,\text{ end in }D')$. Given the vertical path on the event of Lemma~\ref{lem:strip}(b), $X_t-x_0$ is a Brownian motion $H'$ run with the clock $V_t=\int_0^tY^2\le e^{2a}T$. If $x_0\ge0$ (the case $x_0<0$ is symmetric), the horizontal path stays in $[-R,R]$ and ends in $[-R/2,R/2]$ as soon as $\sup_{[0,V_T]}|H'|\le R/2$ and $H'_{V_T}\le0$, which has conditional probability at least $\frac12-4e^{-R^2/(8e^{2a}T)}\ge\frac14$. With Lemma~\ref{lem:strip}(b), $\EE_zN_z\ge\frac1{16}e^{-ca}e^{\gamma_aT}=:C_1^{-1}e^{\gamma_aT}$.

    \emph{Second moment.} $N_z\le N'$, the number of $v\in\cN(T)$ with $|\log Y_v|\le a$ on $[0,T]$. Let $m_t(h)=e^{\beta t}\PP_h(|\ell|\le a\text{ on }[0,t])\le C_ae^{\gamma_at}$ (Lemma~\ref{lem:strip}(a)). By Lemma~\ref{lem:m2}, applied under $\PP_z$ (that is, to functionals composed with $\phi_z$; the common log-height starts at $\log y$), and the Markov property at the branching time $\tau$,
    \begin{equation*}
        \begin{aligned}
        \EE_zN'^2&=\EE_zN'+2\beta\int_0^Te^{\beta\tau}\,\EE\big[\II\{|\ell|\le a\text{ on }[0,\tau]\}\,m_{T-\tau}(\ell_\tau)^2\big]\,d\tau\\
        &\le C_ae^{\gamma_aT}+2\beta C_a^3\int_0^Te^{\gamma_a\tau}e^{2\gamma_a(T-\tau)}\,d\tau\le C'_ae^{2\gamma_aT}.
        \end{aligned}
    \end{equation*}
    By the Paley--Zygmund inequality, $\PP_z(N_z\ge\frac12\EE_zN_z)\ge(\EE_zN_z)^2/(4\EE_zN'^2)\ge C_1^{-2}/(4C'_a)=:q_0$.
\end{proof}

\begin{lem}[Local survival]\label{lem:surv}
    There are $T,R$ and $q_1>0$ such that for every $z\in D'$, $\PP_z(\mathrm{Surv})\ge q_1$, where $\mathrm{Surv}=\{\forall j\in\NN\ \exists u\in\cN(jT):\ z_u(jT)\in D'\}$.
\end{lem}

\begin{proof}
    Fix an integer $T\ge T_0$ such that $k:=\lfloor\frac12C_1^{-1}e^{\gamma_aT}\rfloor$ satisfies $kq_0>1$, and $R=R(T)$. Call a descendant $v\in\cN((j+1)T)$ of $u\in\cN(jT)$ a good child of $u$ if its path on $[jT,(j+1)T]$ stays in $D$ and ends in $D'$. By the branching and Markov properties at time $jT$, conditionally on $\cF_{jT}$ the numbers of good children of the $u\in\cN(jT)$ with $z_u(jT)\in D'$ are independent with the laws of $N_{z_u(jT)}$, and by Lemma~\ref{lem:good} each is at least $k$ with conditional probability $p_u\ge q_0$, a measurable function of $z_u(jT)$. Let $U_{j,u}$ be independent uniform random variables, indexed by $j\in\NN$ and Ulam--Harris labels $u$ and independent of the process, and let $\mathcal H_j=\cF_{jT}\vee\sigma(U_{i,v}:i<j)$. Put $\mathcal G_0=\{\text{root}\}$; given an $\mathcal H_j$-measurable set $\mathcal G_j\subset\cN(jT)$ of particles in $D'$, let $\chi_u=\II\{u\text{ has at least }k\text{ good children}\}\II\{U_{j,u}\le q_0/p_u\}$ for $u\in\mathcal G_j$. Given $\mathcal H_j$, the $\chi_u$, $u\in\mathcal G_j$, are independent Bernoulli$(q_0)$ variables. Let $\mathcal G_{j+1}$ consist of the first $k$, in label order, good children of each $u\in\mathcal G_j$ with $\chi_u=1$; it is $\mathcal H_{j+1}$-measurable. Then $(|\mathcal G_j|)_j$ is a Galton--Watson process with offspring law $k\cdot$Bernoulli$(q_0)$, of mean $kq_0>1$; it survives with probability $q_1>0$, and on survival $\mathrm{Surv}$ occurs.
\end{proof}

In particular, for $\beta>c^2/2$ the process fails to be transient with positive probability.

\begin{proof}[Proof of Proposition~\ref{prop:rec}]
    Let $U\subset\bdr$ be a bounded open interval and $F(U)=\PP(\Lambda\cap U\neq\emptyset)$. (The event is measurable: it holds if and only if for some rational closed interval $U'\subset U$ and all $m$ there are a rational $t\ge m$ and $u\in\cN(t)$ with $z_u(t)$ within distance $1/m$ of $U'$.)

    \emph{Step 1: $F(U)\ge q_1$ for every $U$.} For $z=(x,y)\in D'$, the interval $\phi_z^{-1}(U)=(U-x)/y$ has length at least $|U|e^{-a/2}$ and lies in a fixed bounded set; so there are finitely many open intervals $U_1,\dots,U_N$ such that every $\phi_z^{-1}(U)$, $z\in D'$, contains some $U_i$. Let $q_2=\min_i\PP(\mu_\infty(U_i)>0)$, which is positive since $\EE\mu_\infty(U_i)=\pi_c(U_i)>0$ (Proposition~\ref{prop:constr}(ii)). Since $\mu_\infty=\mu^c$ is carried by $\Lambda_c$ (Proposition~\ref{prop:fixed}(i) with $\theta=0$) and $\Lambda_c\subset\Lambda$, $\mu_\infty(U_i)>0$ implies $\Lambda\cap U_i\neq\emptyset$; and $\Lambda\supset\phi_{z_u(t)}(\Lambda^{(u)})$ for every $u\in\cN(t)$ (Lemma~\ref{lem:acc}(i)). Hence, on the event that some $u\in\cN(jT)$ has $z_u(jT)\in D'$, the branching property gives $\PP(\Lambda\cap U=\emptyset\mid\cF_{jT})\le1-q_2$. By L\'evy's zero--one law the left-hand side tends to $\II\{\Lambda\cap U=\emptyset\}$ almost surely, so $\mathrm{Surv}\cap\{\Lambda\cap U=\emptyset\}$ is a null event, and $F(U)\ge\PP(\mathrm{Surv})\ge q_1$ by Lemma~\ref{lem:surv}, since $(0,1)\in D'$.

    \emph{Step 2: $F(U)=1$.} If $\Lambda\cap U=\emptyset$, then $\Lambda^{(u)}\cap\phi_{z_u(n)}^{-1}(U)=\emptyset$ for all $u\in\cN(n)$. Given $\cF_n$ these events are independent, each of probability at most $1-q_1$ by Step 1, so $\PP(\Lambda\cap U=\emptyset)\le\EE(1-q_1)^{|\cN(n)|}\to0$.

    \emph{Step 3.} By Step 2 applied to all rational intervals, almost surely $\Lambda$ is dense in $\partial\HH$. Since $\Lambda$ is closed (Lemma~\ref{lem:acc}(i)), $\Lambda=\partial\HH$.
\end{proof}

\subsection{Proofs of the main results on the limit set}\label{sec:assembly}

\begin{proof}[Proof of Theorem~\ref{thm:measure}(4) and Theorem~\ref{thm:limitset}(1), (2)]
    For $\beta<c^2/2$ the claims are Proposition~\ref{prop:transient}(ii), (iii). For $\beta=c^2/2$, transience, compactness of $\Lambda$ in $\bdr$ and $\dimH\Lambda=\min(1,c)=\min(1,d)$ are Proposition~\ref{prop:critcase}; note that $d=c$ there. (At $\beta=c^2/2$, moreover, $\Leb(\Lambda)>0$ for $c>1$ by Proposition~\ref{prop:lebpos}, since then $f(s)=c-s/2>1$ for small $s>0$, and $\Leb(\Lambda)=0$ for $c<1$ since $\dimH\Lambda=c<1$.) For $\beta>c^2/2$, $\Lambda=\partial\HH$ by Proposition~\ref{prop:rec}, which is Theorem~\ref{thm:limitset}(2), and so $\dimH\Lambda=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:limitset}(3)]
    Let $\beta<c^2/2$. If $d<1$, then $\dimH\Lambda=d<1$ by Theorem~\ref{thm:measure}(4), so $\Leb(\Lambda)=0$. If $c<1$, then $\sqrt{c^2-2\beta}\ge0>c-1$, and if $c=1$, then $\sqrt{1-2\beta}>0=c-1$ because $\beta<\frac12$; in both cases $d<1$. If $c>1$, then $d<1$ if and only if $c^2-2\beta>(c-1)^2$, that is, $\beta<c-\frac12$. For $c>1$ and $\beta=c-\frac12$ we have $\Leb(\Lambda)=0$ by Proposition~\ref{prop:tangency}. For $c>1$ and $c-\frac12<\beta<c^2/2$ we have $d>1$, that is, $f(s^*)>1$ at $s^*=\sqrt{c^2-2\beta}$, and $\Leb(\Lambda)>0$ by Proposition~\ref{prop:lebpos}. Hence, for $\beta<c^2/2$, almost surely $\Leb(\Lambda)>0$ if $c>1$ and $\beta>c-\frac12$, and almost surely $\Leb(\Lambda)=0$ otherwise.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:newphase}]
    For $c>1$ and $c-\frac12<\beta<c^2/2$, parts (1) and (3) of Theorem~\ref{thm:limitset} apply.
\end{proof}

\printbibliography

\end{document}